\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{fullpage}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,amsfonts}
\usepackage{booktabs}
\usepackage{mathtools}
\usepackage{thm-restate}
\usepackage{nicefrac}
\usepackage{bm}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}

\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=magenta]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\newtheorem{lemma}{Lemma}
\newtheorem{open}{Open Question}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\theoremstyle{remark}

\usepackage{enumitem}
\newenvironment{properties}{\enumerate[label=\textbf{P\arabic*.},leftmargin=1.42cm,ref=P\arabic*,resume]}
{\endenumerate}
\crefname{property}{property}{properties}
\Crefname{property}{Property}{Properties}
\creflabelformat{property}{(#2#1#3)}

\usepackage{tcolorbox}
\renewenvironment{open}{\refstepcounter{open}\begin{tcolorbox}[colback=gray!7,colframe=black,rounded corners]\textbf{Open Question \theopen:}}{\end{tcolorbox}}
\crefname{open}{open question}{open questions}
\Crefname{open}{Open Question}{Open Questions}

\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\DeclareMathOperator{\cost}{cost}
\newcommand{\one}{\mathbf 1}
\newcommand{\Pay}{\mathcal P}
\newcommand{\Ent}{\mathcal E}
\newcommand{\Score}{\mathrm{sc}}
\newcommand{\Fo}{F^{\mathrm{ord}}}
\newcommand{\Scoreo}{\mathrm{sc}^{\mathrm{ord}}}
\newcommand{\Thin}{\mathcal T}
\newcommand{\Comp}{\mathsf{Complete}}
\allowdisplaybreaks[1]
\newcommand{\emdash}{\,---\,}
\renewcommand{\vec}[1]{{\bm{#1}}}

\title{\textbf{Core with Additaments Exists for Participatory Budgeting}}
\author{Benjamin Cookson\\University of Toronto \and Jakob de Raaij\\Harvard University \and Nisarg Shah\\University of Toronto \and Piotr Skowron\\University of Warsaw}
\hypersetup{pdfauthor={Benjamin Cookson, Jakob de Raaij, Nisarg Shah, Piotr Skowron},pdftitle={Core with Additaments Exists for Participatory Budgeting}}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}{\LARGE\bfseries\@title\par}\vspace{.6em}{\normalsize\normalfont\setlength{\tabcolsep}{4pt}\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{0.3em}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We study participatory budgeting, which involves the selection of costly candidates under a budget when voters have additive utilities. The core can be empty in this setting, but it can be restored by comparing each objection with the selected committee together with one additional candidate, called an additament. We show that, at the Droop quota, every election has a committee in the additament core, in which each voter's additament is her favorite unselected candidate. The committee can even be chosen in the additament core+, which also excludes fractional objections; under approval preferences it satisfies core+, which extends the recent existence theorem of \citet{BGP2026} from unit costs and approval preferences to arbitrary costs and additive utilities. 

Our rule, ordered harmonic entropy, sizes each voter's reserve by the candidates left outside the committee. By contrast, the extension of harmonic entropy to arbitrary costs through a cost penalty guarantees only a $(1+3/(\pi^2-6)) \approx 1.77$ approximation of the additament core at the Hare quota, and this factor is tight. 

The justified additament core restricts the additament to come from the objecting group's proposal. A stronger criterion, Lindahl1, provides Lindahl equilibrium based prices. The above committee in the additament core+ can be shown to be $6$-Lindahl1 (and, hence, in the $6$-justified additament core). A separate committee that is $4$-Lindahl1 (thus in the $4$-justified additament core) can also be shown to exist. 

A reduction from undominated sets in ordinal elections, together with a recent construction~\cite{Hex2026}, shows that an approximation of the justified additament core below $2$ may not exist, even at the Hare quota; the same reduction shows that any improvement over the factor of $4$ implies the existence of small undominated sets. Finally, for an integral budget, a committee in the additament core+ at the Hare quota that is also in the additament core at the Droop quota can be computed in strongly polynomial time for unit costs and in pseudopolynomial time for integral costs.

\textbf{Lean verification:} \url{https://github.com/nisarg89/Lean/tree/main/manuscripts/AdditamentCore}

\textbf{Disclosure:} This work builds on the approval core existence result of \citet{BGP2026}. The results in this version are the outcome of a months-long sequence of improvements by various OpenAI models leading up to \mbox{GPT-6.2 Astra}. This version was prepared largely using AI under human guidance, but it is based on an earlier draft written by the authors that contained weaker results. We will upload a polished exposition soon.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Suppose a city must select proposals under a budget. A group comprising a quarter of its residents might reasonably ask whether its members could all be better served by a different selection costing at most a quarter of that budget. The \emph{core} rules out every such objection.

We use candidate and voter terminology throughout. Each candidate has a cost, and each voter assigns a nonnegative utility to each candidate. Her utility for a set is the sum of these values. This model includes participatory budgeting and committee elections. The core can be empty for additive utilities \citep{FMS2018,PPS2021}. It is therefore natural to ask how much the comparison must be relaxed to ensure existence.

One possibility is to compare each objection with the selected committee together with one additional candidate, which \citet{MSWW2022} call an \emph{additament}: a group may object only if each of its members strictly prefers its proposal to the committee and also weakly prefers it to the committee together with the additament. There are several ways to choose the additament. If it is worth one unit of each voter's normalized utility, we obtain the \emph{core up to one}. If it is the voter's favorite unselected candidate, we obtain the \emph{additament core}. If it is her favorite candidate in the group's proposal, as in the approximate core of \citet{PPS2021}, we obtain the \emph{justified additament core}.

For approval preferences and unit costs, \citet{BGP2026} recently proved that the core is always nonempty, and so is a stronger notion called core+, which also excludes fractional objections. Their rule maximizes an objective called harmonic entropy jointly over committees and voter payments. \citet{Sko2026} extends harmonic entropy to additive utilities and arbitrary costs and shows that the resulting rule satisfies the core up to one at the Hare quota. We determine how far harmonic entropy reaches for the additament core and identify the idea needed to go beyond it.

\subsection{Our Results}\label{subsec:results}

\Cref{sec:model} defines these notions formally. Fix a factor $\alpha\ge1$. A group of voters \emph{blocks} a committee $W$ with a proposal $T$ that it can afford if every member strictly prefers $T$ to $W$ and her utility for $T$ is at least $\alpha$ times the sum of her utility for $W$ and an allowance. The allowance is one in the core up to one, the utility of the voter's favorite unselected candidate in the \emph{$\alpha$-additament core}, and the utility of her favorite candidate in $T$ outside $W$ in the \emph{$\alpha$-justified additament core}; we omit the factor when it equals one. Following \citet{BGP2026}, the \emph{additament core+} also excludes fractional deviations, and under approval preferences it coincides with core+ (\Cref{lem:relations}).

We state our existence results at the Droop quota. In an election for $k$ seats, a group of more than $\ell n/(k+1)$ of the $n$ voters can afford a proposal of $\ell$ candidates; \Cref{def:quota} extends this to arbitrary costs. The Hare quota instead requires at least $\ell n/k$ voters, so a guarantee at the Droop quota implies the same guarantee at the Hare quota. Our results for the justified additament core come with personalized prices. A committee is \emph{$\alpha$-Lindahl1} if there are prices, possibly different for different voters, that fund it at the Droop quota with each voter paying at most her share, and under which every proposal with which a voter alone could block the committee at factor $\alpha$ costs her more than her share (\Cref{def:lindahl}). Every $\alpha$-Lindahl1 committee is in the $\alpha$-justified additament core (\Cref{lem:relations}). Our main result is the following.

\begin{restatable}{theorem}{thmmain}\label{thm:main}
At the Droop quota, every election has a committee in the additament core+ that is also $6$-Lindahl1. In particular, under approval preferences, such a committee satisfies core+. This extends the existence of core+ committees \citep[Theorems~6.5 and~8.1]{BGP2026} from unit costs to arbitrary positive costs.
\end{restatable}

Thus a single unselected candidate suffices as an additament for arbitrary positive costs and additive utilities. The committee in \Cref{thm:main} is also in the core up to one and in the $6$-justified additament core, and for unit costs and an integer budget $k\le m$, where $m$ is the number of candidates, it can be chosen to have exactly $k$ members, as in \citet{BGP2026}. The requirement that every member of a blocking group strictly prefers its proposal cannot be dropped (\Cref{ex:weak}), and the Droop condition cannot allow equality (\Cref{sec:model}).

When the committee need not be in the additament core, a separate construction gives a better factor for the justified additament core.

\begin{restatable}{theorem}{thmfour}\label{thm:four}
At the Droop quota, every election has a $4$-Lindahl1 committee.
\end{restatable}

On the other hand, a factor below two is impossible, even at the Hare quota.

\begin{restatable}{theorem}{thmlower}\label{thm:lower}
For every $\alpha<2$, there is an election whose $\alpha$-justified additament core at the Hare quota is empty.
\end{restatable}

Since every deviation affordable at the Hare quota is also affordable at the Droop quota, the $\alpha$-justified additament core of this election at the Droop quota is empty as well. Both \Cref{thm:lower} and the next result reduce from undominated sets in ordinal elections. In an ordinal election, a nonempty set $H$ of candidates is \emph{$\delta$-undominated} if, for every candidate $c$ outside $H$, fewer than $\delta n$ voters prefer $c$ to every member of $H$. The election in \Cref{thm:lower} has unit costs and budget $34$, and it is built from a recent ordinal election without $2/34$-undominated sets of $34$ candidates \citep{Hex2026}; the theorem holds even if only proposals disjoint from the committee may block. Conversely, improving the factor four would give small undominated sets.

\begin{restatable}{theorem}{thmundominated}\label{thm:undominated}
Suppose that, for some $\alpha<4$, the $\alpha$-justified additament core at the Hare quota is nonempty for every unit-cost election. Then, for every positive integer $k$, every ordinal election with at least $k$ candidates has a $4/k$-undominated set of $k$ candidates.
\end{restatable}

Finally, the harmonic entropy rule, extended to arbitrary costs through a cost penalty \citep{Sko2026}, does not achieve the guarantee of \Cref{thm:main}.

\begin{restatable}{theorem}{thmentropy}\label{thm:entropy}
The harmonic entropy rule selects a committee in the core up to one and in the $(1+c_0)$-additament core at the Hare quota, where $c_0=3/(\pi^2-6)<0.776$. No smaller factor holds for this rule.
\end{restatable}

Ordered harmonic entropy also leads to an efficient algorithm at the Hare quota.

\begin{restatable}{theorem}{thmunary}\label{thm:unary}
Given rational utilities and an integral budget $b$, a committee in the additament core+ at the Hare quota that is also in the additament core at the Droop quota can be computed in strongly polynomial time for unit costs, and in time polynomial in the input length and $b$ for integral costs.
\end{restatable}

Computing a committee in the additament core+ at the Droop quota in polynomial time remains open (\Cref{open:compute}).

\subsection{Our Techniques}\label{subsec:techniques}

\paragraph{Payment systems.} Our starting point is the payment-based approach of \citet{BGP2026}. Each voter has one unit of money, which she divides between payments for selected candidates and a reserve. The reserve determines how much she offers, per unit of utility, for each unselected candidate. If no unselected candidate attracts offers covering its cost, then no affordable deviation gives every participating voter a large gain. In harmonic entropy, each voter's reserve pays for one unit of utility, that is, for her favorite candidate, whether or not it is selected. This gives the core up to one and, with a finer estimate, the $(1+c_0)$-additament core of \Cref{thm:entropy}. The obstruction comes from voters whose favorite candidates are all selected: their reserves still pay for a full unit of utility, so their offers for the remaining, less valuable candidates are too small.

\paragraph{Ordered harmonic entropy.} The main idea behind \Cref{thm:main} is to size each voter's reserve by the candidates that are actually left outside the committee. Her reserve pays for her favorite unselected candidate, so she can offer correspondingly more per unit of utility for every unselected candidate. Selecting a candidate can change which unselected candidate is her favorite, and hence the size of her reserve. We account for this by ordering the unselected candidates by her utility and evaluating her money-per-utility ratio when her reserve covers the first of them, the first two, and so on. The resulting objective, \emph{ordered harmonic entropy}, keeps one term of harmonic entropy for each approved unselected candidate when preferences are approval, and drops the terms for hypothetical further candidates. Adding a candidate whose supporters together offer its cost increases this objective by at least that cost. The main difficulty arises when we remove a candidate from a committee that exceeds the budget. Removing it lets voters offer more for other candidates, whose offers may then exceed their costs. We therefore remove the candidate gradually, select any candidate whose offers reach its cost along the way, and show that these additions only increase the objective. To obtain the guarantee at the Droop quota, we run the rule at budgets approaching the cost of the cheapest infeasible committee.

\paragraph{Individual prices.} Requiring the additament to come from the proposal calls for a different argument. \Cref{sec:proposed} repeatedly selects candidates and reduces the weights of voters who benefit from them, which gives the $4$-Lindahl1 prices of \Cref{thm:four}. We round each fractional selection while controlling its cost and the total remaining voter weight, and a voter who receives nothing from the committee stays in the construction until she receives one of her candidates. \Cref{sec:simultaneous} applies this construction to the candidates and the budget left by ordered harmonic entropy. The main step relates that remaining budget to the representation still needed by the voters, measured by how much of her money each voter has spent. The combined committee remains in the additament core+ and is $6$-Lindahl1.

\paragraph{Ordinal reductions.} \Cref{sec:ordinal} replaces each candidate of an ordinal election by $r$ identical copies of cost one, with rapidly decreasing utilities that preserve each voter's ranking. For $\alpha<r$, a committee in the $\alpha$-justified additament core then represents a set of candidates that no outsider defeats with a group of voters large enough to afford its $r$ copies. This gives \Cref{thm:lower,thm:undominated}.

\paragraph{Computation.} The existence proof maximizes the ordered score over all committees, but its two improving moves, adding a candidate whose offers reach its cost and removing a candidate from a committee that exceeds the budget, also drive a local search (\Cref{app:polytime_algorithm}). To prepare a removal without solving an optimization problem, the supporters of the most underfunded selected candidate move their unspent money and the money they pay above a common rate to that candidate. We bound the number of such transfers by tracking how much money each voter pays above a fixed finite set of rates, and we carry out the removal on a uniform time grid, along which the offers change at a bounded rate.

\subsection{Related Work}\label{subsec:related}

\paragraph{Additaments.} \citet{FMS2018} study additive relaxations of the core for indivisible public goods. \citet[Definition~8]{PPS2021} require the additional candidate to come from the proposal and obtain a logarithmic approximation depending on the utility range. \citet[Definition~1.2]{MSWW2022} call the additional candidate an additament, allow it to be any candidate, and obtain a constant approximation for additive utilities. At factor one, our additament core strengthens their notion: their blocking condition requires each member's utility for the proposal to exceed her utility for the committee together with the additament, whereas ours also allows equality when she strictly prefers the proposal to the committee. The guarantee of \citet{SN2026} instead scales the size of a deviating coalition and requires no additament.

\paragraph{Harmonic entropy.} For approval preferences and unit costs, \citet{BGP2026} prove the existence of the core and of core+ at the Hare and Droop quotas. For every quota $q>n/(k+1)$, they compute a committee satisfying core+ at this quota in time polynomial in the input size and in $1/(q-n/(k+1))$. \citet{Sko2026} extends their rule to additive utilities and arbitrary costs and proves that it satisfies the core up to one at the Hare quota. We analyze this extension in \Cref{app:entropy,app:entropy-limit}.

\paragraph{Lindahl prices and ordinal elections.} Personalized prices connect the core to Lindahl equilibrium. \citet{KP2025} study this connection for divisible public goods with funding caps. Our Lindahl1 definition relaxes each voter's demand comparison by one candidate from her proposed alternative, in the spirit of the equilibrium-up-to-one condition of \citet{CFSV2019}. In the ordinal setting, small undominated sets have been studied by \citet{CLRVW2025}, and an election of Condorcet dimension four was recently constructed \citep{Hex2026}, along with elections in which larger sets of candidates are far from undominated. Our reductions explain why certain improvements for additive utilities would also improve ordinal guarantees.

\section{Model}\label{sec:model}

An \emph{election} consists of a finite nonempty set $C$ of $m$ candidates, a finite set $N$ of $n\ge1$ voters, a cost $\cost(c)>0$ for each candidate $c$, a budget $b>0$, and a nonnegative utility $u_i(c)$ of each voter $i$ for each candidate $c$. Write $\cost(A)=\sum_{c\in A}\cost(c)$ and $u_i(A)=\sum_{c\in A}u_i(c)$. A committee $W\subseteq C$ is \emph{feasible} if $\cost(W)\le b$. An election has \emph{unit costs} if every candidate costs one. We assume that every voter has positive utility for at least one candidate, and we normalize each voter's utilities so that $\max_{c\in C}u_i(c)=1$.\footnote{All notions considered here are invariant under multiplying each voter's utilities by a positive scalar (that need not be the same for all voters), provided that the allowance one in the core up to one is replaced by $\max_{c\in C}u_i(c)$. A voter who values no candidate never strictly prefers one committee to another, so she cannot participate in a blocking deviation (\Cref{def:notions}), and her condition in \Cref{def:lindahl} holds vacuously. Letting her assign utility one to an arbitrary candidate therefore does not affect any of our existence results.} In particular, $u_i(c)\in[0,1]$.

Voter $i$ has \emph{approval preferences} if $u_i(c)\in\{0,1\}$ for every candidate. We then write $A_i=\{c\in C:u_i(c)=1\}$ for her approval set.

For $c\notin W$ and $d\in W$, write $W+c=W\cup\{c\}$ and $W-d=W\setminus\{d\}$. We use $(x)_+=\max\{x,0\}$, and every maximum over an empty indexing set is zero. For committees $W$ and $X$, let $a_i(W,X)=\max_{c\in X\setminus W}u_i(c)$ be the utility of voter $i$'s favorite candidate in $X$ outside $W$, and let $a_i(W)=a_i(W,C)$ be the utility of her favorite unselected candidate; in particular, $a_i(C)=0$. Since a selected candidate adds no utility to $W$, we have $u_i(W)+a_i(W,X)=\max_{c\in X}u_i(W\cup\{c\})$ for every nonempty $X$. The selected committee must be feasible, but no comparison in the paper requires the committee together with an additional candidate to be feasible.

\begin{definition}[Quotas]\label{def:quota}
Let $b^+=\min\{\cost(X):X\subseteq C,\ \cost(X)>b\}$ if $\cost(C)>b$, and $b^+=\infty$ otherwise. A nonempty coalition $S\subseteq N$ can \emph{afford} a committee $T\subseteq C$ at the \emph{Droop quota} if $\cost(T)<b^+|S|/n$, and at the \emph{Hare quota} if $\cost(T)\le b|S|/n$.
\end{definition}

For unit costs and an integer budget $k<m$, we have $b^+=k+1$, so a coalition can afford $\ell$ candidates at the Droop quota if and only if it contains more than $\ell n/(k+1)$ voters. Since $b<b^+$, every committee that a coalition can afford at the Hare quota it can also afford at the Droop quota. Every budget $B\in[b,b^+)$ has the same feasible committees as $b$, because a committee of cost greater than $b$ costs at least $b^+$. We write $n/b^+=0$ if $b^+=\infty$, and we use the Droop quota unless stated otherwise.

The Droop condition cannot allow equality. With budget one, two unit-cost candidates, and two voters approving different candidates, we have $b^+=2$, so each voter alone could afford her candidate if equality were allowed. Every feasible committee leaves one of the two candidates unselected, and its supporter would block the committee in each of the notions defined below.

\begin{definition}[Deviations]\label{def:deviation}
A \emph{deviation} $(y,z)$ consists of participation levels $y_i\ge0$ for $i\in N$, not all zero, and amounts $z_c\ge0$ for $c\in C$. Write $\cost(z)=\sum_{c\in C}\cost(c)z_c$. The deviation is \emph{affordable} at the Droop quota if $\sum_{i\in N}y_i>(n/b^+)\cost(z)$, and at the Hare quota if $\sum_{i\in N}y_i\ge(n/b)\cost(z)$. Against a committee $W$, it gives voter $i$ the utility
$$
u_i^W(y,z)=\sum_{c\in C\setminus W}u_i(c)z_c+\sum_{c\in W}u_i(c)\min\{y_i,z_c\}.
$$
\end{definition}

As in \citet{BGP2026}, the participating fraction $y_i$ of voter $i$ obtains $z_c$ units of each unselected candidate and at most $y_i$ units of each selected one. A coalition $S$ proposing a committee $T$ corresponds to the deviation $(S,T)$ with $y_i=1$ for $i\in S$, $y_i=0$ for $i\notin S$, $z_c=1$ for $c\in T$, and $z_c=0$ for $c\notin T$. This deviation is affordable exactly when $S$ can afford $T$, and $u_i^W(S,T)=u_i(T)$ for every $i\in S$. Every deviation that is affordable at the Hare quota is also affordable at the Droop quota.

\begin{definition}[Core and additament cores]\label{def:notions}
Let $\alpha\ge1$, let $W$ be a committee, and let $\theta_i\ge0$ for $i\in N$. A deviation $(y,z)$ \emph{blocks} $W$ with \emph{allowances} $(\theta_i)_{i\in N}$ at factor $\alpha$ if every voter $i$ with $y_i>0$ satisfies
\begin{equation}\label{eq:block}
u_i^W(y,z)>u_i(W)\,y_i\qquad\text{and}\qquad u_i^W(y,z)\ge\alpha\bigl(u_i(W)+\theta_i\bigr)\,y_i.
\end{equation}
A feasible committee $W$ is in
\begin{itemize}
\item the \emph{core} if no affordable deviation $(S,T)$ blocks $W$ with allowances zero at factor one;
\item the \emph{core up to one} if no affordable deviation $(S,T)$ blocks $W$ with allowances one at factor one;
\item the \emph{$\alpha$-additament core} if no affordable deviation $(S,T)$ blocks $W$ with allowances $a_i(W)$ at factor $\alpha$, and in the \emph{$\alpha$-additament core+} if no affordable deviation at all blocks $W$ with these allowances;
\item the \emph{$\alpha$-justified additament core} if no affordable deviation $(S,T)$ blocks $W$ with allowances $a_i(W,T)$ at factor $\alpha$.
\end{itemize}
Under approval preferences, $W$ satisfies \emph{core+} if no affordable deviation blocks $W$ with allowances one at factor one. We omit the factor when it equals one.
\end{definition}

For a deviation $(S,T)$, \Cref{eq:block} says that every member strictly prefers $T$ to $W$ and that $u_i(T)\ge\alpha\max_{c\in X}u_i(W\cup\{c\})$, where $X=C$ for the additament core and $X=T$ for the justified additament core. Following \citet[Definition~1.2]{MSWW2022}, we call the maximizing candidate the \emph{additament}; it may differ between voters. Following \citet{BGP2026}, the notions marked with a plus also exclude fractional deviations; the justified additament core considers only deviations $(S,T)$, because its allowance depends on $T$. The justified additament core restricts the additament to the proposal, as in \citet[Definition~8]{PPS2021}; this does not restrict the proposal itself, which may overlap $W$. The strict preference in \Cref{eq:block} excludes proposals that do not improve on $W$, such as the empty committee. At factor one, the additament core is stronger than the $1$-core of \citet[Definition~1.2]{MSWW2022}, whose blocking condition $u_i(T)>u_i(W)+a_i(W)$ is strict; \Cref{ex:weak} below shows that their notion does not imply the core up to one.

\begin{definition}[Lindahl1]\label{def:lindahl}
Let $\alpha\ge1$. A feasible committee $W$ is \emph{$\alpha$-Lindahl1} if there are prices $\pi_i(c)\ge0$ for $i\in N$ and $c\in C$ such that, writing $\pi_i(A)=\sum_{c\in A}\pi_i(c)$,
\begin{align*}
\pi_i(W)&\le1 &&(i\in N),\\
\sum_{i\in N}\pi_i(c)&=(n/b^+)\cost(c) &&(c\in W),\\
\sum_{i\in N}\pi_i(c)&\le(n/b^+)\cost(c) &&(c\notin W),
\end{align*}
and $\pi_i(T)>1$ for every voter $i$ and committee $T\subseteq C$ with $u_i(T)>u_i(W)$ and $u_i(T)\ge\alpha\bigl(u_i(W)+a_i(W,T)\bigr)$.
\end{definition}

The last condition says that every committee with which voter $i$ alone would block $W$ at factor $\alpha$ costs her more than her budget, even if its cost exceeds $b$. Prices may differ between voters, and a voter may pay for a candidate to whom she assigns zero utility. These prices fund $W$ at the Droop quota. Raising the prices of the selected candidates until each $c\in W$ has total price $(n/b)\cost(c)$, using voters who still spend less than one, gives prices with the same properties at the Hare quota, because $(n/b)\cost(W)\le n$.

\begin{lemma}\label{lem:relations}
The following hold at the Hare and at the Droop quota.
\begin{enumerate}[label=(\alph*)]
\item\label{lem:relations:one} Every committee in the additament core is in the core up to one.
\item\label{lem:relations:approval} Under approval preferences, the additament core, the core up to one, and the core coincide, and so do the additament core+ and core+.
\item\label{lem:relations:plus} Under approval preferences, unit costs, and an integer budget $k<m$, a committee satisfies core+ if and only if it satisfies core+ as defined by \citet[Definition~3.1 and Section~8]{BGP2026} at the same quota.
\item\label{lem:relations:lindahl} Every $\alpha$-Lindahl1 committee is in the $\alpha$-justified additament core.
\end{enumerate}
\end{lemma}
\begin{proof}
For \ref{lem:relations:one}, since $a_i(W)\le1$, every deviation that blocks $W$ with allowances one also blocks it with allowances $a_i(W)$. For \ref{lem:relations:approval}, let preferences be approval, so that $a_i(W)\in\{0,1\}$. For a deviation $(S,T)$, all utilities are integers, so $u_i(T)>u_i(W)$ implies $u_i(T)\ge u_i(W)+1\ge u_i(W)+a_i(W)$; hence $(S,T)$ blocks $W$ with allowances zero if and only if it blocks $W$ with allowances one, and if and only if it blocks $W$ with allowances $a_i(W)$. For an arbitrary deviation, a voter with $y_i>0$ and $u_i^W(y,z)>u_i(W)y_i$ approves some unselected candidate, because $\sum_{c\in W}u_i(c)\min\{y_i,z_c\}\le u_i(W)y_i$. Then $a_i(W)=1$, so the deviation blocks $W$ with allowances $a_i(W)$ if and only if it blocks $W$ with allowances one.

For \ref{lem:relations:plus}, under approval preferences we have $u_i(W)=|A_i\cap W|$ and $u_i^W(y,z)=\sum_{c\in A_i\setminus W}z_c+\sum_{c\in A_i\cap W}\min\{y_i,z_c\}$. Hence the second inequality in \Cref{eq:block}, with allowance one at factor one, is the blocking inequality of core+ \citep[Definition~3.1]{BGP2026}. Their inequality holds trivially for voters with $y_i=0$, and for $y_i>0$ it implies the first inequality in \Cref{eq:block}. With unit costs and $b=k<m$, we have $b^+=k+1$, so our affordability conditions are theirs at the Hare quota $n/k$ and at the Droop quota $n/(k+1)$, where their condition is also strict \citep[Section~8]{BGP2026}.

For \ref{lem:relations:lindahl}, let $W$ be $\alpha$-Lindahl1, and suppose that a deviation $(S,T)$ affordable at the Droop quota blocks $W$ with allowances $a_i(W,T)$ at factor $\alpha$. Then $\pi_i(T)>1$ for every $i\in S$, so
$$
|S|<\sum_{i\in S}\pi_i(T)\le\sum_{c\in T}\sum_{i\in N}\pi_i(c)\le\frac n{b^+}\cost(T)<|S|,
$$
a contradiction. The Hare quota follows because every deviation affordable at the Hare quota is affordable at the Droop quota.
\end{proof}

Thus \Cref{def:notions} extends core+ to arbitrary positive costs. The following example shows that the strict preference in \Cref{eq:block} is needed.

\begin{example}\label{ex:weak}
There is one voter, two unit-cost candidates $c$ and $d$, and budget one, and the voter approves only $c$. The committee $\{c\}$ is in the core, in the core up to one, and in the additament core+, because every deviation gives the voter utility at most $y_1=u_1(\{c\})\,y_1$. Without the strict preference in \Cref{eq:block}, however, the deviation $(\{1\},\{c\})$ would block every feasible committee $W$ with allowances $a_1(W)$, because $u_1(\{c\})=1=u_1(W)+a_1(W)$. The committee $\{d\}$ is blocked by this deviation even with the strict preference, so it is not in the additament core. It is, however, in the $1$-core of \citet[Definition~1.2]{MSWW2022}, because no committee gives the voter more than $1=u_1(\{c,d\})$. Thus their notion does not imply the core up to one.
\end{example}

\section{The Additament Core}\label{sec:exact-candidate}

We now show that the additament core+ is nonempty (\Cref{lem:exact-droop}), which is the first part of \Cref{thm:main}; \Cref{sec:simultaneous} extends the committee to obtain $6$-Lindahl1 prices. Recall that $a_i(W)$ is the utility of voter $i$'s favorite unselected candidate. A deviation blocks $W$ in the additament core+ if every participating voter strictly prefers it to $W$ and $u_i^W(y,z)\ge(u_i(W)+a_i(W))\,y_i$. For comparison, the harmonic entropy rule achieves only the $(1+c_0)$-additament core, and no smaller factor holds for it (\Cref{thm:entropy}). \Cref{app:polytime_algorithm} turns the arguments of this section into an algorithm (\Cref{thm:unary}).

\subsection{Payment Systems}\label{subsec:payment_certificates}

Our starting point is the payment-based approach of \citet{BGP2026}. Each voter has one unit of money, which she divides between payments for the selected candidates and a reserve. We allow the reserve to be intended for different amounts of utility for different voters. Their harmonic entropy rule uses one unit of utility for every voter, whereas we will use the utility of the voter's favorite unselected candidate.

\begin{definition}[Payment system]\label{def:payment-system}
Let $W\subseteq C$ be a committee and let $t_i>0$ for every $i\in N$. A \emph{payment system} for $W$ with \emph{reserve sizes} $(t_i)_{i\in N}$ consists of nonnegative payments $p_i(c)$ for $i\in N$ and $c\in W$, and nonnegative reserves $r_i$ for $i\in N$, such that the following conditions hold, where $\sigma_i=r_i/t_i$.
\begin{properties}
\item\label{property:bounded_payments} Each voter has one unit of money: $r_i+\sum_{c\in W}p_i(c)=1$ for all $i\in N$.
\item\label{property:overfunded_insiders} No candidate in $W$ is overfunded:\footnote{Since the total (virtual) money of the voters is $n$ and the total (real) budget is $b$, candidate costs are rescaled by $q=\nicefrac{n}{b}$.} $\sum_{i\in N}p_i(c)\le q\cdot\cost(c)$ for all $c\in W$.
\item\label{property:money-per-utility} Each payment is bounded by the voter's money-per-utility ratio times her utility: $p_i(c)\le\sigma_i u_i(c)$ for all $i\in N$ and $c\in W$.
\end{properties}
We call $\sigma_i$ voter $i$'s \emph{money-per-utility ratio}. When all reserve sizes equal one, we simply speak of a payment system for $W$, and we write $\Pay(W)$ for the set of these. Given levels $\kappa_i\ge1$, voter $i$ \emph{offers} $\kappa_i\sigma_iu_i(c)$ for every candidate $c\notin W$. The payment system is \emph{stable} at levels $(\kappa_i)_{i\in N}$ if
\begin{properties}
\item\label{property:strong_funded_outsiders} no candidate outside of $W$ is funded by these offers: $\sum_{i\in N}\kappa_i\sigma_i u_i(c)<q\cdot\cost(c)$ for all $c\in C\setminus W$.
\end{properties}
It is \emph{weakly stable} at these levels if \labelcref{property:strong_funded_outsiders} holds with $\le$ in place of $<$.
\end{definition}

To motivate the definitions, it is helpful to think of $\sigma_i$ as the price that voter $i$ is currently willing to pay per unit of utility: her reserve $r_i=t_i\sigma_i$ is exactly enough to pay for $t_i$ units of utility at this ratio. \labelcref{property:money-per-utility} requires that $i$ pays no more than this ratio for any selected candidate. In a stable payment system with $\kappa_i=1$, no candidate outside the committee is affordable if every voter is willing to fund it at her current money-per-utility ratio. For $\kappa_i>1$, this property is strengthened further by allowing $i$ to offer $\kappa_i$ times her ratio. By \labelcref{property:bounded_payments,property:money-per-utility}, $1=r_i+\sum_{c\in W}p_i(c)\le\sigma_i(t_i+u_i(W))$, so every voter has a positive ratio:
\begin{equation}\label{eq:rate-lower}
\sigma_i\ge\frac1{t_i+u_i(W)}>0.
\end{equation}
It turns out that a stable payment system is sufficient to guarantee that $W$ is\emdash almost\emdash in the core.

\begin{lemma}\label{lem:payment-certificate}
Let $W$ be a feasible committee with a payment system with reserve sizes $(t_i)_{i\in N}$ that is stable at levels $\kappa_i\ge1$. Then every deviation $(y,z)$ that is affordable at the Hare quota has a voter $i$ with $y_i>0$ and $u_i^W(y,z)<(u_i(W)+t_i/\kappa_i)\,y_i$.
\end{lemma}
\begin{proof}
Define voter $i$'s willingness to pay as $\lambda_i(c)=p_i(c)$ for $c\in W$ and $\lambda_i(c)=\kappa_i\sigma_iu_i(c)$ for $c\notin W$, and her charge for the deviation as $\chi_i=\sum_{c\in C}\lambda_i(c)z_c$. Suppose, to the contrary, that every voter with $y_i>0$ satisfies $u_i^W(y,z)\ge(u_i(W)+t_i/\kappa_i)\,y_i$, and fix such a voter. Since $\sum_{c\in W}u_i(c)\min\{y_i,z_c\}=u_i(W)y_i-\sum_{c\in W}u_i(c)(y_i-z_c)_+$, we have
\begin{align}
\chi_i
&=\sum_{c\in W}p_i(c)z_c+\kappa_i\sigma_i\Bigl(u_i^W(y,z)-u_i(W)y_i+\sum_{c\in W}u_i(c)(y_i-z_c)_+\Bigr)\notag\\
&\ge\sum_{c\in W}p_i(c)\bigl(z_c+(y_i-z_c)_+\bigr)+\kappa_i\sigma_i\bigl(u_i^W(y,z)-u_i(W)y_i\bigr)\notag\\
&\ge(1-t_i\sigma_i)\,y_i+\kappa_i\sigma_i\bigl(u_i^W(y,z)-u_i(W)y_i\bigr)\notag\\
&=y_i+\sigma_i\bigl(\kappa_i(u_i^W(y,z)-u_i(W)y_i)-t_iy_i\bigr)\ \ge\ y_i,\label{eq:willingness}
\end{align}
where the first inequality uses $p_i(c)\le\sigma_iu_i(c)\le\kappa_i\sigma_iu_i(c)$ for $c\in W$, the second uses $z_c+(y_i-z_c)_+\ge y_i$ together with \labelcref{property:bounded_payments} and $r_i=t_i\sigma_i$, and the last uses our assumption.

Some unselected candidate $c$ has $z_c>0$: otherwise every voter with $y_i>0$ would have $u_i^W(y,z)=\sum_{c\in W}u_i(c)\min\{y_i,z_c\}\le u_i(W)y_i$, contradicting the assumption because $t_i>0$. Since every charge is nonnegative, the total charge satisfies
$$
\sum_{i:\,y_i>0}\chi_i\le\sum_{c\in C}z_c\sum_{i\in N}\lambda_i(c)<\sum_{c\in C}q\cdot\cost(c)z_c=q\cdot\cost(z)\le\sum_{i\in N}y_i,
$$
where the strict inequality uses \labelcref{property:overfunded_insiders} for the candidates in $W$, \labelcref{property:strong_funded_outsiders} for those outside $W$, and an unselected candidate with $z_c>0$, and the last inequality is affordability at the Hare quota. This contradicts $\chi_i\ge y_i$ for every voter with $y_i>0$.
\end{proof}

For reserve sizes one and levels $\kappa_i=1$, the lemma shows that no deviation affordable at the Hare quota blocks $W$ with allowances one, so $W$ is in the core up to one at the Hare quota; this is the guarantee that harmonic entropy certifies. Larger levels $\kappa_i$ give stronger guarantees, such as the approximate additament core of \Cref{thm:entropy}. We take a different route: we keep $\kappa_i=1$, but let the reserve of voter $i$ cover only $a_i(W)$ units of utility, the utility of her favorite unselected candidate.

\subsection{Overview: Beyond Harmonic Entropy}\label{subsec:exact-overview}

By \Cref{lem:payment-certificate}, it suffices to find a feasible committee $W$ with a stable payment system whose reserve sizes are $t_i=a_i(W)$ (when $a_i(W)=0$, \Cref{subsec:exact-payments} replaces this size by a small positive number): no deviation can then block $W$ with allowances $a_i(W)$. \citet{BGP2026} find stable payment systems with reserve sizes one by maximizing harmonic entropy. To describe this objective, let $\sigma(t)$ be the money-per-utility ratio that a voter would have if her reserve had to pay for $t$ units of utility, with her payments for selected candidates reduced as necessary; \Cref{subsec:exact-score} defines it formally. With reserve size one, her ratio is $\sigma(1)$, and her harmonic entropy is, apart from constants, minus the sum of $\sigma(1),\sigma(2),\sigma(3),\ldots$. When a candidate of utility $v$ is added and she pays for it at her new ratio, every term $\sigma(\ell)$ moves to $\sigma(\ell+v)$. The function $\sigma$ is convex, so the total decrease of all terms is at least $v\sigma(1)$, which is her offer for the candidate. Hence, if the offers for an unselected candidate cover its cost, adding it increases harmonic entropy by at least its cost.

The extension of this rule to additive utilities and arbitrary costs \citep{Sko2026} gives no more than the $(1+c_0)$-additament core (\Cref{thm:entropy}). The obstruction comes from voters whose favorite candidates are all selected. Such a voter keeps a reserve for a full unit of utility, but every candidate she can still obtain may give her much less, so at her ratio $\sigma(1)$ her offers for the remaining candidates are too small. With a reserve for $a_i(W)$ units of utility, her offer for a candidate of utility $v$ is $v\sigma(a_i(W))$ instead, which can be much larger, and we need a gain of at least this amount. To obtain it, we evaluate her ratio not at reserve sizes $1,2,3,\ldots$, but at reserve sizes that correspond to her actual unselected candidates. We order these candidates by her utility, $v_1\ge v_2\ge\cdots$, and evaluate her ratio when her reserve must pay for her first $j$ favorite unselected candidates, for every $j$. This gives ordered harmonic entropy (\Cref{def:ordered-entropy}). Selecting a candidate removes its entry from the voter's list, and the same convexity argument shows that her ordered harmonic entropy increases by at least her offer (\Cref{lem:exact-add}).

Two complications remain. First, harmonic entropy can add a candidate even when the offers for it exceed its cost: it mixes the payments after the addition with the old ones so that the candidate is paid exactly its cost, and concavity guarantees a proportional gain. This relies on the fact that a selected candidate for which a voter pays nothing does not change her harmonic entropy. In ordered harmonic entropy, selecting a candidate removes its entry from the voter's list even if she pays nothing for it, which moves her later entries to higher ratios and can lower the objective.\footnote{For example, let $W=\varnothing$ and consider a voter without payments, so that her ratio is $1/t$ at reserve size $t$, who values two candidates at one and $24$ candidates at $1/2$. Selecting one of her two favorite candidates without any payment from her lowers her ordered harmonic entropy by more than $0.01$.} We therefore maximize ordered harmonic entropy only over weakly stable payment systems, so that the offers for a candidate never exceed its cost. Second, this constraint complicates the removal of a candidate from a committee that exceeds the budget. Removing a candidate leaves the voters more money for the other selected candidates and raises their money-per-utility ratios, so their offers for unselected candidates increase and weak stability may fail. We therefore remove the candidate gradually and add every unselected candidate whose offers reach its cost along the way. The key step, \Cref{lem:exact-removal-addition}, shows that the gain from each such addition persists until the removal is complete.

The rest of this section is organized accordingly. \Cref{subsec:exact-payments} specializes payment systems to reserves for the favorite unselected candidate, and \Cref{subsec:exact-score} defines ordered harmonic entropy and the corresponding rule. \Cref{subsec:exact-addition} shows that the selected payment system is stable, and \Cref{subsec:exact-removal} shows that the selected committee is feasible. \Cref{subsec:exact-quotas} passes to the Droop quota.

\subsection{Reserving Money for the Favorite Unselected Candidate}\label{subsec:exact-payments}

A voter who values no unselected candidate cannot strictly prefer any deviation to $W$, so she needs no reserve. Payment systems, however, require positive reserve sizes, and ordered harmonic entropy needs her money-per-utility ratio. We therefore fix a number $\varphi>0$ smaller than every positive utility in the election, say half the smallest one, and call it the \emph{phantom utility}. For a committee $W$ and a voter $i$, put
$$
\bar a_i(W)=\max\{a_i(W),\varphi\}.
$$
Throughout this section, we use payment systems for $W$ with reserve sizes $\bar a_i(W)$ (\Cref{def:payment-system}). Voter $i$'s money-per-utility ratio is $\sigma_i=r_i/\bar a_i(W)$, and she offers $\sigma_iu_i(c)$ for every $c\notin W$. Stability and weak stability always refer to levels $\kappa_i=1$. The following lemma reduces the additament core+ to finding such a payment system.

\begin{lemma}\label{lem:exact-certificate}
Let $W$ be a feasible committee with a stable payment system with reserve sizes $\bar a_i(W)$. Then $W$ is in the additament core+ at the Hare quota.
\end{lemma}
\begin{proof}
Suppose that a deviation $(y,z)$ affordable at the Hare quota blocks $W$ with allowances $a_i(W)$. Every voter with $y_i>0$ satisfies $u_i^W(y,z)>u_i(W)y_i\ge\sum_{c\in W}u_i(c)\min\{y_i,z_c\}$, so she assigns positive utility to some unselected candidate. Hence $a_i(W)>0$, and $\bar a_i(W)=a_i(W)$ because $\varphi$ is smaller than every positive utility. Thus every voter with $y_i>0$ satisfies $u_i^W(y,z)\ge(u_i(W)+\bar a_i(W))\,y_i$, contradicting \Cref{lem:payment-certificate} with $\kappa_i=1$.
\end{proof}

\subsection{Ordered Harmonic Entropy}\label{subsec:exact-score}

To define the objective, we need a voter's money-per-utility ratio when her reserve must pay for more utility than in her payment system. Assume that a voter, whose index we omit, currently pays $p(c)$ for each selected candidate $c\in W$ and keeps a reserve for $t_0$ units of utility at ratio $\sigma$. Let us consider increasing her reserve size to some $t\ge t_0$, for instance because new candidates of total utility $t-t_0$ are added and she pays for them at her ratio. How should her payments change? At her new ratio $\sigma'$, her reserve should equal $t\sigma'$. However, if her ratio decreases, \labelcref{property:money-per-utility} may be violated for a selected candidate whose money-per-utility ratio exceeds the new ratio. In this case, we also reduce her payment for such a candidate, up to the point where its money-per-utility ratio matches her new ratio. Since the voter still has exactly one unit of money, the new ratio solves \Cref{eq:exact-rate} below. \Cref{fig:ordinary-thinning} illustrates this operation with a water-filling plot similar to the ones in \citet{BGP2026}. We will also apply this calculation to amounts that do not form a payment system, so we state it for arbitrary nonnegative amounts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=4.2cm,font=\small]
\begin{scope}
\draw[fill=blue!15] (0,0) rectangle (.5,.2);
\draw[fill=blue!15] (.65,0) rectangle (1.65,.45);
\draw[fill=gray!20] (1.8,0) rectangle (2.8,.45);
\node at (.25,.1) {$\tfrac1{10}$};
\node at (1.15,.21) {$\tfrac9{20}$};
\node at (2.3,.21) {$\tfrac9{20}$};
\node[below] at (.25,0) {$c_1$};
\node[below] at (1.15,0) {$c_2$};
\node[below] at (2.3,0) {reserve};
\node at (1.4,.61) {Before adding $c_3$};
\end{scope}
\begin{scope}[xshift=4.7cm]
\draw[fill=blue!15] (0,0) rectangle (.5,.2);
\draw[fill=blue!15] (.65,0) rectangle (1.65,.30);
\draw[fill=green!17] (1.8,0) rectangle (2.8,.30);
\draw[fill=gray!20] (2.95,0) rectangle (3.95,.30);
\draw[dashed] (.65,.30) -- (.65,.45) -- (1.65,.45) -- (1.65,.30);
\draw[dashed] (2.95,.30) -- (2.95,.45) -- (3.95,.45) -- (3.95,.30);
\node at (.25,.1) {$\tfrac1{10}$};
\node at (1.15,.15) {$\tfrac3{10}$};
\node at (2.3,.15) {$\tfrac3{10}$};
\node at (3.45,.15) {$\tfrac3{10}$};
\node[below] at (.25,0) {$c_1$};
\node[below] at (1.15,0) {$c_2$};
\node[below] at (2.3,0) {$c_3$};
\node[below] at (3.45,0) {reserve};
\node at (2,.61) {After adding $c_3$};
\end{scope}
\end{tikzpicture}
\caption{Clipping a voter's payments when her reserve must pay for one more unit of utility, here to pay for an added candidate $c_3$ with $u(c_3)=1$. The width of each rectangle is the voter's utility for the candidate, its height is her money-per-utility ratio for it, and its area is her payment; the reserve has width one. Here $u(c_1)=1/2$ and $u(c_2)=1$. The new ratio is $3/10$, and the reserve together with the payment for $c_3$ now pays for two units of utility at this ratio. The payment of $1/10$ for $c_1$ corresponds to the ratio $1/5$, which is below the new ratio, so it is kept, whereas the payment for $c_2$ and the reserve each give up $3/20$ to pay for $c_3$.}\label{fig:ordinary-thinning}
\end{figure}

\begin{definition}[Clipping]\label{def:clipping}
Fix a committee $W$ and a voter, whose index we omit, and let $\widehat p(c)\ge0$ for $c\in W$. For $t>0$, let $\sigma^{\widehat p}(t)$ be the unique $\sigma>0$ with
\begin{equation}\label{eq:exact-rate}
\underbrace{t\sigma}_{\text{reserve for $t$ units}}+\sum_{c\in W}\underbrace{\min\set*{\widehat p(c),u(c)\sigma}}_{\substack{\text{payment for $c$ at}\\\text{money-per-utility ratio $\le\sigma$}}}=1.
\end{equation}
\emph{Clipping} the amounts $\widehat p$ at reserve size $t$ means paying $\min\{\widehat p(c),u(c)\sigma^{\widehat p}(t)\}$ for each $c\in W$ and keeping the reserve $t\sigma^{\widehat p}(t)$. For a voter $i$ with payments $\vec p_i$ in a payment system with reserve sizes $\bar a_i(W)$, we write $\sigma_i(t)=\sigma^{\vec p_i}(t)$.
\end{definition}

The left-hand side of \Cref{eq:exact-rate} is continuous and strictly increasing in $\sigma$, it is zero at $\sigma=0$, and it is unbounded, so $\sigma^{\widehat p}(t)$ is well defined. For a payment system with reserve sizes $\bar a_i(W)$, substituting $\sigma_i$ into \Cref{eq:exact-rate} at $t=\bar a_i(W)$ gives $r_i+\sum_{c\in W}p_i(c)=1$ by \labelcref{property:bounded_payments,property:money-per-utility}, so $\sigma_i(\bar a_i(W))=\sigma_i$. We use the following properties of clipping.

\begin{lemma}\label{prop:clipping}
For every committee $W$ and every voter with amounts $\widehat p(c)\ge0$ for $c\in W$, the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{prop:clipping:shape} The function $t\mapsto\sigma^{\widehat p}(t)$ is continuous, strictly decreasing, and convex on $t>0$. Moreover, $\sigma^{\widehat p}(t)$ is continuous in the amounts and weakly decreases when an amount increases.
\item\label{prop:clipping:clip} Let $t_0>0$, and let $\vec p$ be the payments obtained by clipping $\widehat p$ at reserve size $t_0$. Then $\sigma^{\vec p}(t)=\sigma^{\widehat p}(t)$ for every $t\ge t_0$. If, for every $c\in W$, the amounts of all voters for $c$ total at most $q\cdot\cost(c)$, then clipping each voter's amounts at a reserve size $t_i>0$ gives a payment system for $W$ with reserve sizes $(t_i)_{i\in N}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For \ref{prop:clipping:shape}, write $u(J)=\sum_{c\in J}u(c)$ and $\widehat p(J)=\sum_{c\in J}\widehat p(c)$ for $J\subseteq W$. We claim that
$$
\sigma^{\widehat p}(t)=\max_{J\subseteq W}\frac{1-\widehat p(W\setminus J)}{t+u(J)}.
$$
For every $\sigma\ge0$, the left-hand side of \Cref{eq:exact-rate} equals the minimum of $(t+u(J))\sigma+\widehat p(W\setminus J)$ over all $J\subseteq W$, attained by the set $J$ of candidates with $u(c)\sigma\le\widehat p(c)$. Hence it is at least one if and only if $\sigma$ is at least every ratio in the claim. Since the left-hand side is strictly increasing in $\sigma$, its solution is the smallest $\sigma$ at which it is at least one, which proves the claim. The ratio for $J=W$ is $1/(t+u(W))>0$, so only ratios with positive numerators can attain the maximum. Each of them is continuous, strictly decreasing, and convex in $t$, and each ratio is continuous in the amounts and weakly decreasing in each amount. These properties carry over to the maximum.

For \ref{prop:clipping:clip}, let $\sigma_0=\sigma^{\widehat p}(t_0)$, so that $p(c)=\min\{\widehat p(c),u(c)\sigma_0\}$. For $t\ge t_0$, part \ref{prop:clipping:shape} gives $\sigma^{\widehat p}(t)\le\sigma_0$, and for every $\sigma\le\sigma_0$ we have $\min\{p(c),u(c)\sigma\}=\min\{\widehat p(c),u(c)\sigma\}$. Hence $\sigma^{\widehat p}(t)$ also solves \Cref{eq:exact-rate} for the amounts $\vec p$, so $\sigma^{\vec p}(t)=\sigma^{\widehat p}(t)$. For the second claim, \Cref{eq:exact-rate} at $t=t_i$ gives \labelcref{property:bounded_payments}, every payment is at most $u(c)\sigma_0=u(c)r_i/t_i$, which is \labelcref{property:money-per-utility}, and every payment is at most its amount, which gives \labelcref{property:overfunded_insiders}.
\end{proof}

We can now define the objective.

\begin{definition}[Ordered harmonic entropy]\label{def:ordered-entropy}
Let $W$ be a committee and $(\vec p_i)_{i\in N}$ a payment system for $W$ with reserve sizes $\bar a_i(W)$. For a voter $i$, list the utilities $u_i(c)$ of the unselected candidates $c\in C\setminus W$ with $u_i(c)>0$, together with the phantom utility $\varphi$, in decreasing order $v_1\ge v_2\ge\cdots$; each candidate contributes its own entry even when utilities tie. Let $s_j=v_1+\cdots+v_j$. The \emph{ordered harmonic entropy} of voter $i$ and the \emph{ordered score} are
$$
\Fo_i(W,\vec p_i)=-\sum_jv_j\sigma_i(s_j)
\qquad\text{and}\qquad
\Scoreo(W,\vec p)=\sum_{i\in N}\Fo_i(W,\vec p_i)-q\cdot\cost(W).
$$
\end{definition}

\begin{definition}[Ordered harmonic entropy rule]\label{def:exact-score}
The \emph{ordered harmonic entropy rule} selects a committee $W$ together with a weakly stable payment system $\vec p$ for $W$ with reserve sizes $\bar a_i(W)$ that maximize $\Scoreo(W,\vec p)$, breaking ties in favor of maximum total cost of $W$.
\end{definition}
We call a pair $(W,\vec p)$ \emph{eligible} if $\vec p$ is a weakly stable payment system for $W$ with reserve sizes $\bar a_i(W)$, so the rule maximizes the ordered score over eligible pairs.

The first entry of voter $i$'s list is $v_1=\bar a_i(W)$, so the first term of her ordered harmonic entropy is $-\bar a_i(W)\sigma_i=-r_i$. More generally, $v_j\sigma_i(s_j)$ is the amount she would pay for her $j$th favorite unselected candidate if her first $j$ favorite unselected candidates were added to the committee and she clipped her payments, as in \Cref{fig:ordinary-thinning}, to pay for all of them at a common ratio. The objective is larger when these amounts are smaller, that is, when her current payments leave more room for the candidates she can still obtain. Harmonic entropy evaluates the voter's ratio at reserve sizes $1,2,3,\ldots$, that is, for an unbounded sequence of hypothetical candidates of unit utility (see \Cref{subsec:exact-overview} and \Cref{app:entropy}). Ordered harmonic entropy evaluates it only for her actual unselected candidates; \Cref{fig:ordered-entropy} illustrates the difference. For instance, consider an approval voter who approves $M\ge1$ unselected candidates. Her reserve size is one, and her list consists of $M$ entries equal to one followed by $\varphi$. For the same payments, her ordered harmonic entropy therefore keeps the terms $-\sigma_i(1),\ldots,-\sigma_i(M)$ of her harmonic entropy, drops all further terms, and adds a phantom term. The phantom entry ensures that the list is nonempty, so that every voter has a money-per-utility ratio; it does not correspond to a candidate.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.45cm,y=3.4cm,font=\small]
\begin{scope}
\foreach \a/\b in {0/1,1/2,2/3} {
  \fill[blue!15] (\a,0) rectangle (\b,{0.9/(\b+0.5)});
  \draw (\a,0) rectangle (\b,{0.9/(\b+0.5)});
  \draw (\b,0) -- (\b,-0.03) node[below] {$\b$};
}
\draw[thick,domain=0.4:3.5,samples=60] plot (\x,{0.9/(\x+0.5)});
\draw[->] (0,0) -- (3.75,0) node[below] {$t$};
\draw[->] (0,0) -- (0,1.05) node[above] {$\sigma(t)$};
\node at (3.4,0.12) {$\cdots$};
\node at (1.85,-0.27) {Harmonic entropy};
\end{scope}
\begin{scope}[xshift=7.2cm]
\foreach \a/\b/\l in {0/1/v_1,1/1.7/v_2,1.7/2.15/v_3,2.15/2.4/\varphi} {
  \fill[blue!15] (\a,0) rectangle (\b,{0.9/(\b+0.5)});
  \draw (\a,0) rectangle (\b,{0.9/(\b+0.5)});
  \node[below] at ({(\a+\b)/2},0) {$\l$};
}
\draw[thick,domain=0.4:3.0,samples=60] plot (\x,{0.9/(\x+0.5)});
\draw[->] (0,0) -- (3.25,0) node[below] {$t$};
\draw[->] (0,0) -- (0,1.05) node[above] {$\sigma(t)$};
\node at (1.6,-0.27) {Ordered harmonic entropy};
\end{scope}
\end{tikzpicture}
\caption{A voter's money-per-utility ratio $\sigma(t)$ when her reserve must pay for $t$ units of utility (curve). Left: apart from constants, harmonic entropy is minus the total area of the rectangles of width one with heights $\sigma(1),\sigma(2),\sigma(3),\ldots$. Right: ordered harmonic entropy is minus the total area of the rectangles whose widths are the utilities $v_1\ge v_2\ge v_3$ of her unselected candidates and the phantom utility $\varphi$, each with the height of the curve at its right end. Selecting the candidate of utility $v_2$, with the voter paying her offer for it, removes its rectangle; the first rectangle then takes the height of the curve $v_2$ units further to the right, and the later rectangles keep their heights.}\label{fig:ordered-entropy}
\end{figure}

A maximizing pair in \Cref{def:exact-score} exists. For a fixed committee $W$, the payment systems with reserve sizes $\bar a_i(W)$ form a compact set, since every condition in \Cref{def:payment-system} is closed. By \Cref{prop:clipping}\ref{prop:clipping:shape}, every $\sigma_i(t)$ is continuous in the payments, so weak stability is a closed condition and the ordered score is continuous. The committee $W=C$ with every voter keeping all of her money in reserve is eligible, since no candidate is unselected. Since there are finitely many committees, the maximum is attained. As for harmonic entropy, the maximization ranges over all committees, including infeasible ones.

\begin{example}\label{ex:ordered}
Suppose $W=\varnothing$ and a voter values a candidate $x$ at one and a candidate $y$ at $1/2$, and let $\varphi<1/2$. Her list is $(1,1/2,\varphi)$. Since she makes no payments, $\sigma(t)=1/t$, her money-per-utility ratio is $\sigma(1)=1$, and she offers $1/2$ for $y$. Suppose that we select $y$ and use her offer as her amount for $y$. Clipping at the new reserve size one gives the ratio $\sigma'$ with $\sigma'+\min\{1/2,\sigma'/2\}=1$, so $\sigma'=2/3$ and she pays $1/3$ for $y$. The term for $x$ rises from $-1$ to $-2/3$, and the term $-\frac12\sigma(3/2)=-1/3$ for $y$ disappears. The phantom term is unchanged: its prefix sum drops from $3/2+\varphi$ to $1+\varphi$, and the new ratio at $1+\varphi$ equals the old ratio $1/(3/2+\varphi)$. In total, her ordered harmonic entropy increases by $2/3$, which exceeds her offer of $1/2$.
\end{example}

\subsection{Adding a Candidate}\label{subsec:exact-addition}

We first show that the selected payment system is stable, and not merely weakly stable. Suppose the offers for an unselected candidate total its cost. We can then select the candidate, let each voter use her offer as her amount for it, and clip. As \Cref{ex:ordered} suggests, removing the candidate from a voter's list increases her ordered harmonic entropy by at least her offer, so the total increase covers the cost. We state the underlying calculation for an arbitrary decreasing convex function, since we will use it again during removals.

Consider a finite list $v_1\ge v_2\ge\cdots$ of positive numbers with prefix sums $s_h$ and the value $-\sum_hv_hg(s_h)$ for a function $g$. Suppose we remove the entry $v_j$ and give each remaining entry with prefix sum $s$ in the new list the value $g(s+v_j)$. Entries before $v_j$ keep their prefix sums and move from $g(s_h)$ to $g(s_h+v_j)$, while entries after $v_j$ have new prefix sums $s_h-v_j$ and keep their values $g(s_h)$. The increase in value is therefore the left-hand side below.

\begin{lemma}[List addition]\label{lem:exact-add}
Let $v_1\ge v_2\ge\cdots$ be a finite list of positive numbers with prefix sums $s_h=v_1+\cdots+v_h$, let $g$ be decreasing and convex on $[v_1,\infty)$, and let $j$ be an index of the list. Then
$$
v_jg(s_j)+\sum_{h<j}v_h\bigl(g(s_h)-g(s_h+v_j)\bigr)\ge v_jg(v_1).
$$
\end{lemma}
\begin{proof}
For $h<j$ we have $v_j\le v_{h+1}=s_{h+1}-s_h$. By convexity, the decrease of $g$ over the first $v_j$ units of $[s_h,s_{h+1}]$ is at least a $v_j/v_{h+1}$ fraction of its decrease over the whole interval, so $g(s_h)-g(s_h+v_j)\ge\frac{v_j}{v_{h+1}}(g(s_h)-g(s_{h+1}))\ge0$. Since $v_h\ge v_{h+1}$, the $h$th summand is at least $v_j(g(s_h)-g(s_{h+1}))$. Summing over $h<j$ telescopes to $v_j(g(s_1)-g(s_j))$, and adding $v_jg(s_j)$ gives $v_jg(s_1)=v_jg(v_1)$.
\end{proof}

\begin{lemma}[Addition]\label{prop:exact-slack}
The payment system selected by the ordered harmonic entropy rule is stable.
\end{lemma}
\begin{proof}
Let $(W,\vec p)$ be the selected pair, and suppose to the contrary that the offers for some $c\notin W$ total $q\cdot\cost(c)$; by weak stability, they cannot exceed it. For each voter $i$, take her payments $p_i(c')$ for $c'\in W$ and her offer $\sigma_iu_i(c)$ for $c$ as amounts, and clip them at reserve size $\bar a_i(W+c)$. Since the amounts for $c$ total $q\cdot\cost(c)$, \Cref{prop:clipping}\ref{prop:clipping:clip} shows that this gives a payment system for $W+c$ with reserve sizes $\bar a_i(W+c)$.

Fix a voter $i$. If $u_i(c)=0$, her amount for $c$ is zero, so her ratios, her list, and her ordered harmonic entropy do not change. Otherwise, let $v=u_i(c)$ and let $\sigma'_i(t)$ be her new ratio when her reserve pays for $t$ units of utility. We claim that $\sigma'_i(t)=\sigma_i(t+v)$ for every $t\ge\bar a_i(W+c)$. Indeed, $\bar a_i(W+c)+v\ge\bar a_i(W)$, because either $c$ is her favorite unselected candidate in $W$ or $\bar a_i(W+c)=\bar a_i(W)$. Hence $\sigma_i(t+v)\le\sigma_i$ and $\min\{\sigma_iv,v\sigma_i(t+v)\}=v\sigma_i(t+v)$. Substituting $\sigma_i(t+v)$ into \Cref{eq:exact-rate} for $W+c$ therefore gives the equation defining $\sigma_i(t+v)$ for $W$. By \Cref{prop:clipping}\ref{prop:clipping:clip}, clipping does not change these ratios. Her list for $W+c$ arises from her list for $W$ by removing the entry $v$, and every prefix sum of the new list is at least its first entry $\bar a_i(W+c)$. Thus \Cref{lem:exact-add} with $g=\sigma_i$ shows that her ordered harmonic entropy increases by at least $v\sigma_i(\bar a_i(W))=\sigma_iv$, her offer for $c$. Moreover, her new money-per-utility ratio is $\sigma_i(\bar a_i(W+c)+v)\le\sigma_i$, so her offers for the remaining unselected candidates weakly decrease, and the new payment system is weakly stable.

Summing over the voters, the total ordered harmonic entropy increases by at least $q\cdot\cost(c)$, so the ordered score does not decrease while the total cost of the committee increases. This contradicts the tie-break in \Cref{def:exact-score}.
\end{proof}

\subsection{Removing a Candidate}\label{subsec:exact-removal}

It remains to show that the selected committee is feasible. Suppose it costs more than $b$, so that its cost in voter money, $q\cdot\cost(W)$, exceeds the voters' $n$ units of money. As in the corresponding argument for harmonic entropy (\Cref{lem:deletion}), we let the voters spend their reserves on candidates that are not yet fully funded and find a candidate $d$ that remains underfunded. Removing $d$ should lower the voters' ordered harmonic entropy by less than the cost $q\cdot\cost(d)$ that it saves. There is an additional difficulty: when $d$ is removed, voters who value $d$ have more money for the other candidates, so their offers for unselected candidates may exceed these candidates' costs, and the new pair need not be eligible. We therefore remove $d$ gradually and add any unselected candidate as soon as its offers reach its cost. We first find $d$, then bound the loss from removing $d$ without additions, and finally show that the gain from each addition persists until the removal is complete. Throughout, given nonnegative amounts $\widehat p_i(c)$ for the selected candidates, we call $c$ \emph{underfunded} if its amounts total less than $q\cdot\cost(c)$, and \emph{fully funded} if they total exactly $q\cdot\cost(c)$.

\begin{lemma}\label{lem:exact-extend}
Let $(W,\vec p)$ be the pair selected by the ordered harmonic entropy rule, and suppose that $q\cdot\cost(W)>n$. There are amounts $\widehat p_i(c)\ge p_i(c)$ for $i\in N$ and $c\in W$, and a candidate $d\in W$, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{lem:exact-extend:caps} Each voter's amounts total at most one, the amounts for every $c\in W$ total at most $q\cdot\cost(c)$, and the amounts for $d$ total strictly less than $q\cdot\cost(d)$.
\item\label{lem:exact-extend:clip} For every voter $i$ and $c\in W$, $\min\{\widehat p_i(c),\sigma_iu_i(c)\}=p_i(c)$, and $\widehat p_i(c)=0$ if $u_i(c)=0$.
\item\label{lem:exact-extend:top} Every voter $i$ with $u_i(d)>0$ has amounts totaling exactly one, and $\widehat p_i(d)/u_i(d)\ge\widehat p_i(c)/u_i(c)$ for every $c\in W$ with $u_i(c)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first show that every $c\in W$ with $\sum_ip_i(c)<q\cdot\cost(c)$ satisfies $p_i(c)=\sigma_iu_i(c)$ for every voter $i$. Suppose that $p_i(c)<\sigma_iu_i(c)$ for some voter $i$. Increase her amount for $c$ to $p_i(c)+\varepsilon$, where $\varepsilon>0$ is small enough that the amounts for $c$ still total at most $q\cdot\cost(c)$, keep her other payments as amounts, and clip at reserve size $\bar a_i(W)$. By \Cref{prop:clipping}, this gives a payment system for $W$ with reserve sizes $\bar a_i(W)$, and her ratio $\sigma_i(t)$ weakly decreases for every $t$. Substituting $\sigma_i$ into \Cref{eq:exact-rate} for the new amounts at $t=\bar a_i(W)$ gives a value larger than one, because $\min\{p_i(c)+\varepsilon,u_i(c)\sigma_i\}>p_i(c)$; hence her money-per-utility ratio strictly decreases. Her offers therefore weakly decrease, so the new payment system is weakly stable, and her ordered harmonic entropy strictly increases through its first term $-\bar a_i(W)\sigma_i$. The other voters are unaffected, contradicting the maximality of $(W,\vec p)$.

Now start with $\widehat p=\vec p$ and let the voters raise their amounts continuously as follows. At every moment, each voter whose amounts total less than one raises her amount for every candidate $c\in W$ whose amounts total less than $q\cdot\cost(c)$ at speed $u_i(c)$, so that her amount per unit of utility for each of these candidates increases at speed one. A candidate stops receiving increases once its amounts total $q\cdot\cost(c)$, and a voter stops once her amounts total one. All speeds are constant between consecutive stopping events, and each event stops a voter or a candidate, so after finitely many events no amount increases any more. Let $\widehat p$ be the final amounts.

Only candidates that were underfunded at the start receive increases, and the first part shows that their payments were $p_i(c)=\sigma_iu_i(c)$. Moreover, a voter never raises her amount for a candidate she values at zero, and her payment for such a candidate is zero by \labelcref{property:money-per-utility}. This proves \ref{lem:exact-extend:clip}. The amounts of all voters total at most $n<q\cdot\cost(W)$, so some candidate $d$ is still underfunded at the end; together with the stopping rules, this proves \ref{lem:exact-extend:caps}. Finally, let $u_i(d)>0$. If voter $i$'s amounts totaled less than one at the end, she would still be raising her amount for $d$, so they total exactly one. Since $d$ was underfunded throughout, her amount per unit of utility for $d$ started at $\sigma_i$ and increased at speed one for as long as she raised amounts. Every other candidate she values started at most at $\sigma_i$ by \labelcref{property:money-per-utility} and increased at speed at most one during the same time. This proves \ref{lem:exact-extend:top}.
\end{proof}

Fix $(W,\vec p)$, the amounts $\widehat p$, and the candidate $d$ from \Cref{lem:exact-extend}. We now remove $d$ gradually. Fix a voter, whose index we omit, and let $\zeta\in[0,u(d)]$ be the part of her utility for $d$ that has been removed so far. We think of $d$ as split into a selected part of utility $u(d)-\zeta$ and an unselected part of utility $\zeta$. If $u(d)>0$, the voter pays for the selected part at her highest ratio $\widehat p(d)/u(d)$, and the unselected part appears in her list as an additional entry of utility $\zeta$ once $\zeta>0$. Let $X$ be the set of the other currently selected candidates. Initially $X=W-d$, and her amount for each $c\in X$ is $\widehat p(c)$. Whenever a candidate is added during the removal, we set her amount for it to her offer at that time. For the current $X$ and amounts, let $\psi(t)=\sigma^{\widehat p}(t+u(d))$ computed for the committee $X$, that is, the unique solution of
\begin{equation}\label{eq:exact-removal-rate}
(t+u(d))\psi(t)+\sum_{c\in X}\min\set*{\widehat p(c),u(c)\psi(t)}=1,
\end{equation}
for $t\ge0$ if $u(d)>0$ and for $t>0$ if $u(d)=0$. By \Cref{prop:clipping}\ref{prop:clipping:shape}, $\psi$ is decreasing and convex, and adding a candidate with a nonnegative amount weakly lowers $\psi$.

The function $\psi$ gives the voter's ratios throughout the removal: when her reserve pays for $s\ge \zeta$ units of utility, her money-per-utility ratio is $\psi(s-\zeta)$. If $u(d)=0$, then $\zeta=0$ and this is the definition of $\psi$. If $u(d)>0$, then initially $\psi(0)=\widehat p(d)/u(d)$: by \Cref{lem:exact-extend}\ref{lem:exact-extend:clip} and \ref{lem:exact-extend:top}, substituting this ratio into \Cref{eq:exact-removal-rate} turns every minimum into $\widehat p(c)$, and the left-hand side becomes the total of her amounts, which is one. Additions only lower $\psi$, so $\psi(s-\zeta)\le\widehat p(d)/u(d)$ throughout. In this case, her ratio at reserve size $s$ solves
$$
s\sigma+(u(d)-\zeta)\min\set*{\frac{\widehat p(d)}{u(d)},\sigma}+\sum_{c\in X}\min\set*{\widehat p(c),u(c)\sigma}=1,
$$
and since $\psi(s-\zeta)\le\widehat p(d)/u(d)$, substituting $\sigma=\psi(s-\zeta)$ reduces this equation to \Cref{eq:exact-removal-rate} at $t=s-\zeta$.

Let $v_1\ge v_2\ge\cdots$ be the positive utilities of the currently unselected candidates other than $d$, together with the phantom utility $\varphi$, and let $s_j=v_1+\cdots+v_j$ and $s_0=0$. Inserting the entry $\zeta$, after any entries of equal utility, gives the voter's list during the removal. The first $\ell=|\{j:v_j\ge \zeta\}|$ entries keep their prefix sums $s_j$, the entry $\zeta$ has prefix sum $s_\ell+\zeta$, and the remaining entries have prefix sums $s_j+\zeta$. Her ordered harmonic entropy during the removal is therefore
\begin{equation}\label{eq:exact-moving-score}
\Phi(\zeta)=-\sum_{j\le\ell}v_j\psi(s_j-\zeta)-\zeta\psi(s_\ell)-\sum_{j>\ell}v_j\psi(s_j).
\end{equation}
Her offer for an unselected candidate $c\ne d$ is $u(c)\psi(\max\{v_1,\zeta\}-\zeta)$, because the first entry of her list is $\max\{v_1,\zeta\}$.

At $\zeta=0$ and with the initial amounts, $\Phi(0)$ equals her ordered harmonic entropy $\Fo_i(W,\vec p_i)$. Indeed, for $t\ge\bar a_i(W)$, the ratio computed from the amounts $\widehat p$ is at most $\sigma_i(t)\le\sigma_i$ because $\widehat p\ge\vec p$, and for ratios at most $\sigma_i$, \Cref{lem:exact-extend}\ref{lem:exact-extend:clip} shows that $\widehat p$ and $\vec p$ give the same minima in \Cref{eq:exact-rate}. At $\zeta=u(d)$, the candidate $d$ is unselected, and by \Cref{prop:clipping}\ref{prop:clipping:clip}, clipping her current amounts at her new reserve size gives payments for the current committee whose ordered harmonic entropy is $\Phi(u(d))$. Intermediate values of $\zeta$ are used only to compare these two committees. We first bound the loss from the removal when no candidate is added.

\begin{lemma}[Removal]\label{lem:exact-removal-cost}
With $X=W-d$ and the initial amounts, $\Phi(0)-\Phi(u(d))\le\widehat p(d)$.
\end{lemma}
\begin{proof}
If $u(d)=0$, both sides vanish. Otherwise, with $\ell=|\{j:v_j\ge u(d)\}|$, \Cref{eq:exact-moving-score} gives
$$
\Phi(0)-\Phi(u(d))=u(d)\psi(s_\ell)+\sum_{j\le\ell}v_j\bigl(\psi(s_j-u(d))-\psi(s_j)\bigr).
$$
For $j\le\ell$ we have $u(d)\le v_j=s_j-s_{j-1}$. By convexity, the decrease of $\psi$ over the last $u(d)$ units of $[s_{j-1},s_j]$ is at most a $u(d)/v_j$ fraction of its decrease over the whole interval, so the $j$th summand is at most $u(d)(\psi(s_{j-1})-\psi(s_j))$. These bounds telescope to $u(d)(\psi(0)-\psi(s_\ell))$, and therefore $\Phi(0)-\Phi(u(d))\le u(d)\psi(0)=\widehat p(d)$.
\end{proof}

When the offers for some candidate reach its cost during the removal, adding it increases the total ordered harmonic entropy by at least its cost, by the argument of \Cref{prop:exact-slack}. We also need this gain to persist as the rest of $d$ is removed. The next lemma makes this comparison for a single voter.

\begin{lemma}[Addition during a removal]\label{lem:exact-removal-addition}
Suppose that an unselected candidate $c\ne d$ is added when the removed utility is $\zeta_0$, with amount equal to the voter's offer $u(c)\psi(\max\{v_1,\zeta_0\}-\zeta_0)$. Let $\widetilde\psi$ be the solution of \Cref{eq:exact-removal-rate} after adding $c$ with this amount to $X$. For $\zeta\in[\zeta_0,u(d)]$, let $\Phi(\zeta)$ be given by \Cref{eq:exact-moving-score}, and let $\widetilde\Phi(\zeta)$ be given by the same formula with $\widetilde\psi$ in place of $\psi$ and with the entry $u(c)$ removed from the list; all other candidates and amounts are the same. Then
$$
\widetilde\Phi(u(d))-\Phi(u(d))\ \ge\ \widetilde\Phi(\zeta_0)-\Phi(\zeta_0)\ \ge\ u(c)\psi(\max\{v_1,\zeta_0\}-\zeta_0).
$$
Moreover, at $\zeta_0$, her offers for the remaining unselected candidates weakly decrease.
\end{lemma}

The second inequality and the statement about offers follow from \Cref{lem:exact-add}, exactly as in \Cref{prop:exact-slack}. For the first inequality, adding $c$ removes one entry from the voter's list and weakly lowers her ratios. In \Cref{app:exact-moving}, we compare the rates at which $\widetilde\Phi$ and $\Phi$ decrease as $\zeta$ grows, term by term in \Cref{eq:exact-moving-score}, and show that $\widetilde\Phi$ decreases at most as fast as $\Phi$. We can now show that the selected committee is feasible.

\begin{lemma}\label{prop:exact-feasible}
The committee selected by the ordered harmonic entropy rule is feasible.
\end{lemma}
\begin{proof}
Let $(W,\vec p)$ be the selected pair, suppose that $q\cdot\cost(W)>n$, and choose $\widehat p$ and $d$ as in \Cref{lem:exact-extend}. Increase $\theta$ continuously from $0$ to $1$, and let each voter $i$ have removed utility $\zeta_i=\theta u_i(d)$ of $d$ at time $\theta$. Whenever the offers for an unselected candidate $c\ne d$ total $q\cdot\cost(c)$, add $c$ to the committee and give each voter the amount for $c$ equal to her current offer. If several candidates reach their costs simultaneously, add one of them and check the others again. Between additions, all offers are continuous in $\theta$, so we can stop at the first time an equality occurs. At an addition, all other offers weakly decrease by \Cref{lem:exact-removal-addition}. Every addition selects a distinct candidate outside $W$, so there are at most $|C\setminus W|$ additions, and we reach $\theta=1$ with the offers for every unselected candidate $c\ne d$ totaling at most $q\cdot\cost(c)$.

Let $D$ be the set of added candidates and $W'=(W-d)\cup D$. The amounts for every candidate in $W-d$ total at most its cost in voter money by \Cref{lem:exact-extend}\ref{lem:exact-extend:caps}, and the amounts for every candidate in $D$ total exactly its cost. By \Cref{prop:clipping}\ref{prop:clipping:clip}, clipping each voter's amounts at reserve size $\bar a_i(W')$ gives a payment system for $W'$ with reserve sizes $\bar a_i(W')$, and voter $i$'s ordered harmonic entropy for it is $\Phi_i(u_i(d))$, computed with all additions. Its offers for unselected candidates other than $d$ total at most their costs. Let $\psi_i$ be voter $i$'s final function. If $u_i(d)>0$, her offer for $d$ is $u_i(d)\psi_i(\max\{v_1,u_i(d)\}-u_i(d))\le u_i(d)\psi_i(0)\le\widehat p_i(d)$, because $\psi_i$ is decreasing and additions only lowered it from its initial value $\widehat p_i(d)/u_i(d)$ at zero. If $u_i(d)=0$, her offer for $d$ is zero. By \Cref{lem:exact-extend}\ref{lem:exact-extend:caps}, the offers for $d$ total less than $q\cdot\cost(d)$. Hence $W'$ with this payment system is eligible.

Finally, we compare the scores. Fix a voter $i$. Without additions, \Cref{lem:exact-removal-cost} shows that her ordered harmonic entropy at $\zeta_i=u_i(d)$ is at least $\Fo_i(W,\vec p_i)-\widehat p_i(d)$. Now include the additions one at a time, in the order in which they occurred. When an addition is included, apply \Cref{lem:exact-removal-addition} with all earlier additions present in both alternatives: her ordered harmonic entropy at $\zeta_i=u_i(d)$ increases by at least her amount for the added candidate. Summing over the additions and the voters, and using that the amounts for each added candidate total its cost in voter money, the total ordered harmonic entropy for $W'$ is at least $\sum_i\Fo_i(W,\vec p_i)-\sum_i\widehat p_i(d)+q\cdot\cost(D)$. Since $\cost(W')=\cost(W)-\cost(d)+\cost(D)$, the ordered score of $W'$ exceeds that of $(W,\vec p)$ by at least
$$
q\cdot\cost(d)-\sum_{i\in N}\widehat p_i(d)>0.
$$
This contradicts the maximality of $(W,\vec p)$.
\end{proof}

\subsection{The Droop Quota}\label{subsec:exact-quotas}

At the Hare quota, the proof is now complete: \Cref{prop:exact-slack,prop:exact-feasible} give a feasible committee with a stable payment system, and \Cref{lem:exact-certificate} shows that it is in the additament core+ at the Hare quota. To pass to the Droop quota, we run the rule at budgets approaching $b^+$ from below. We first show that adding candidates preserves the additament core+; \Cref{sec:simultaneous} uses this to extend the committee.

\begin{lemma}\label{lem:extension}
Let $W\subseteq W'$. Every deviation that blocks $W'$ with allowances $a_i(W')$ also blocks $W$ with allowances $a_i(W)$. In particular, if $W$ is in the additament core+ and $W'$ is feasible, then $W'$ is in the additament core+.
\end{lemma}
\begin{proof}
Fix a deviation $(y,z)$ and a voter $i$ with $y_i>0$. Each candidate $c\in W'\setminus W$ contributes $u_i(c)z_c$ to $u_i^W(y,z)$ and $u_i(c)\min\{y_i,z_c\}\le u_i(c)z_c$ to $u_i^{W'}(y,z)$, and all other contributions coincide, so $u_i^W(y,z)\ge u_i^{W'}(y,z)$. A candidate outside $W$ either remains outside $W'$ or belongs to $W'\setminus W$, so $a_i(W)\le a_i(W')+u_i(W'\setminus W)$, that is, $u_i(W)+a_i(W)\le u_i(W')+a_i(W')$. If $(y,z)$ blocks $W'$, then $u_i^W(y,z)\ge u_i^{W'}(y,z)>u_i(W')y_i\ge u_i(W)y_i$ and $u_i^W(y,z)\ge(u_i(W')+a_i(W'))y_i\ge(u_i(W)+a_i(W))y_i$. Affordability does not depend on the committee.
\end{proof}

\begin{lemma}\label{lem:exact-droop}
Suppose that $\cost(C)>b$, and let $B_j\in[b,b^+)$ increase to $b^+$. Run the ordered harmonic entropy rule at each budget $B_j$, that is, with $q$ replaced by $n/B_j$, keeping the same phantom utility. Some committee $W$ is selected for infinitely many $j$. Every such $W$ is feasible, and every feasible committee $W'\supseteq W$ is in the additament core+.
\end{lemma}
\begin{proof}
There are finitely many committees, so some $W$ is selected for infinitely many $j$; we restrict attention to these indices. By \Cref{prop:exact-feasible}, $\cost(W)\le B_j<b^+$, and hence $\cost(W)\le b$. Let $(y,z)$ be a deviation affordable at the Droop quota, so that $\sum_iy_i>(n/b^+)\cost(z)$. Since $B_j$ increases to $b^+$, we have $\sum_iy_i\ge(n/B_j)\cost(z)$ for all sufficiently large $j$, so $(y,z)$ is affordable at the Hare quota for budget $B_j$. By \Cref{prop:exact-slack,lem:exact-certificate} at such a budget, $(y,z)$ does not block $W$. Hence $W$ is in the additament core+, and \Cref{lem:extension} extends this to every feasible $W'\supseteq W$.
\end{proof}

If $\cost(C)\le b$, the committee $C$ is in the additament core+, because $u_i^C(y,z)\le u_i(C)y_i$ for every deviation. Together with \Cref{lem:exact-droop}, the additament core+ is therefore always nonempty.

\section{The Justified Additament Core}\label{sec:proposed}

Requiring the additament to belong to the proposal calls for a different argument. We repeatedly select candidates and reduce the weights of voters who benefit from them. The resulting committee comes with individual prices, which prove the following theorem.

\thmfour*

By \Cref{lem:relations}, the committee in \Cref{thm:four} is in the $4$-justified additament core.

\subsection{A Factor of Four for Arbitrary Costs}\label{sec:four}

The construction is summarized in \Cref{lem:completion} below. It selects a committee $Z$ within a budget $K$ and assigns to every voter a price for every unselected candidate. The total price of a candidate is at most a constant times its share of the budget, whereas an individual voter's price for a candidate is large if the candidate gives her a lot of utility compared with what she receives from $Z$. The nonnegative weights $\omega_i$ record how much of each voter remains in the construction; her budget in \Cref{def:lindahl} is always one. Allowing arbitrary weights lets us reuse the same construction in \Cref{sec:simultaneous} with the budget left by ordered harmonic entropy. Individual prices are measured by the following function. For $U,t\ge0$, define
\[
g_U(t)=\begin{cases}\min\{1,2t/(U+t)\},&t>0,\\0,&t=0.\end{cases}
\]

\begin{lemma}\label{lem:completion}
Let $D$ be a finite set of candidates with positive costs, let $K>0$, and let $\omega_i\ge0$, with $\nu=\sum_i\omega_i>0$. There is a committee $Z\subseteq D$ with $\cost(Z)\le K$ and nonnegative numbers $Q_i(c)$ for $c\in D\setminus Z$ such that
\begin{equation}\label{eq:completion}
Q_i(c)\ge\omega_i g_{u_i(Z)}(u_i(c)),\qquad
\sum_iQ_i(c)<L_*\frac\nu K\cost(c),
\qquad L_*=\frac{197}{40}<5.
\end{equation}
When $\nu=0$, take $Z=\varnothing$ and $Q_i(c)=0$: the individual lower bound still holds, and all total prices are zero.
\end{lemma}

Here is the construction underlying the lemma. With remaining budget $K$, first select all remaining candidates and stop if their total cost is at most $5K/7$. Otherwise choose fractional candidate weights $x_c\in[0,1]$ of total cost $5K/7$ and a scale $s_i\ge0$ for each voter. Transform her singleton values to $1-e^{-u_i(c)/s_i}$. At scale zero this is the indicator of positive utility. A fixed-point argument chooses $x,s$ so that each voter with a positive scale receives transformed fractional utility $5/2$ and each candidate with $x_c<1$ has bounded total transformed value relative to its cost.

We round the fractional selection while controlling the sum of remaining voter weights plus a multiple of the selected candidates' cost. The resulting committee $O$ costs strictly less than $K$. Voter $i$'s weight becomes $\omega_i e^{-u_i(O)/s_i}$ when $s_i>0$, and zero otherwise. The ratio of total voter weight to remaining budget decreases by a fixed factor, allowing us to repeat on the unselected candidates with the budget actually left.

The important comparison follows one voter through \emph{all} phases. The sum of her transformed values, with these decreasing weights, is at least $\omega_i g_{u_i(Z)}(u_i(c))$. Thus a candidate has bounded total price but a substantial price for a voter who received little utility. \Cref{sec:cost-construction} proves existence and termination of the construction and both inequalities in \Cref{eq:completion}.

The constants balance three requirements. In each phase, the fractional selection spends $5/7$ of the remaining budget and calibrates every voter with positive scale to transformed utility $5/2$. The total transformed value of a candidate outside the fractional selection, which is its total price in this phase, is then at most $(5/2)/(5/7)=7/2$ times its cost relative to the remaining budget. Rounding preserves an upper bound on the remaining weight plus $\rho\nu/K$ times the selected cost, for a constant $\rho<1$. After the fractional selection, this quantity is at most $(e^{-5/2}+5\rho/7)\nu$, so the ratio of total weight to remaining budget decreases by a factor of $\rho$ whenever $e^{-5/2}<2\rho/7$. The prices of all phases thus form a geometric series, and a candidate's total price is at most $L_*=\frac{7/2}{1-\rho}$ times its cost relative to the initial budget. On the other hand, \Cref{lem:demand} below shows that if a voter who receives positive utility from the committee could block it alone at factor four with a proposal, then her total price for the proposal is at least five, so we need $L_*<5$. The simultaneous guarantee in \Cref{sec:simultaneous} needs the slightly stronger bound $L_*<133/27$. The choice $\rho=57/197$, with $L_*=197/40$, satisfies all of these conditions.

The next lemma converts a large utility gain into a large total price. We use it with $r=5$ for \Cref{thm:four} and with $r=7$ in \Cref{sec:simultaneous}.

\begin{lemma}\label{lem:demand}
Let $t_1,\ldots,t_d\ge0$ have maximum $h$, and let $U\ge0$. For $r\in\{5,7\}$,
\[
\sum_jt_j>\frac r2U+(r-1)h
\quad\Longrightarrow\quad \sum_jg_U(t_j)\ge r.
\]
\end{lemma}
\begin{proof}
The premise implies $h>0$. If $U=0$, more than $r-1$ positive terms are needed, each contributing one. If $0<h\le U$, then
$$
\sum_jg_U(t_j)\ge\frac{2\sum_jt_j}{U+h}
>\frac{rU+2(r-1)h}{U+h}\ge r.
$$
If $h>U>0$, let $a$ terms be at least $U$. For $a\ge r$ they suffice. Otherwise $a\le r-1$, their total value is at most $ah$, and each smaller term contributes at least $t_j/U$. The total contribution is therefore greater than
$$
a+\frac r2+(r-1-a)\frac hU
\ge\frac{3r}{2}-1\ge r.
$$
This covers every case.
\end{proof}

\Cref{lem:demand} uses that the voter receives positive utility from the committee. If $U=0$, its premise requires a total of more than $(r-1)h$, whereas a proposal of four candidates that each give the voter utility $h$ gives her exactly $4h$, which is four times her utility for the committee together with any one of them. \Cref{lem:completion} charges her at least one for each of these candidates, a total of four, which is less than $L_*$. With such a proposal, she could block the committee alone at factor four, so we need slightly higher prices from voters who receive nothing from the committee. In the construction above, a voter at scale zero pays her full current weight for every candidate she values and then leaves the construction, even if the phase selects none of these candidates. We instead let such a voter pay up to $5/4$ times her weight and keep part of her weight when the phase selects none of the candidates she values, so that she continues to pay in later phases until she receives one of them. \Cref{sec:strict-four} carries out this modification and proves the following strengthening of \Cref{lem:completion}.

\begin{lemma}\label{lem:completion-strict}
Under the assumptions of \Cref{lem:completion}, there are a committee $Z$ and prices $Q_i(c)$ that satisfy \Cref{eq:completion} and, in addition,
$$
Q_i(c)\ge\frac54\,\omega_i\qquad\text{whenever }u_i(Z)=0\text{ and }u_i(c)>0.
$$
\end{lemma}

\begin{proof}[Proof of \Cref{thm:four}]
If $\cost(C)\le b$, then $b^+=\infty$; take $W=C$ with all prices zero. No committee $T$ satisfies $u_i(T)>u_i(C)$, so all conditions of \Cref{def:lindahl} hold. Otherwise, put $\gamma=(L_*+5)/2$, so that $L_*<\gamma<5$. Choose $B\in[b,b^+)$ with $B>(L_*/\gamma)b^+$, apply \Cref{lem:completion-strict} with $D=C$, $K=B$, and $\omega_i=1$ for every voter, and let $W=Z$. Then $\cost(W)\le B$, and hence $\cost(W)\le b$. Set
$$
\pi_i(c)=\begin{cases}\cost(c)/b^+,&c\in W,\\Q_i(c)/\gamma,&c\notin W.\end{cases}
$$
Each voter pays $\cost(W)/b^+\le1$ for $W$, and every $c\in W$ has total price $(n/b^+)\cost(c)$. For every $c\notin W$, \Cref{eq:completion} gives
$$
\sum_{i\in N}\pi_i(c)<\frac{L_*}{\gamma}\cdot\frac nB\cost(c)<\frac n{b^+}\cost(c).
$$

It remains to verify the last condition of \Cref{def:lindahl}. Fix a voter $i$ and a committee $T$ with $u_i(T)>u_i(W)$ and $u_i(T)\ge4(u_i(W)+a_i(W,T))$; we show that $\pi_i(T)>1$. Let $U=u_i(W)$, $A=T\setminus W$, and $h=a_i(W,T)=\max_{c\in A}u_i(c)$, and write $Q_i(A)=\sum_{c\in A}Q_i(c)$. Since $u_i(T\cap W)\le U$, we have $u_i(A)\ge3U+4h$. We show $Q_i(A)\ge5$ in two cases. If $U>0$, then $u_i(A)>(5/2)U+4h$, and \Cref{lem:demand} with $r=5$, together with \Cref{eq:completion}, gives $Q_i(A)\ge\sum_{c\in A}g_U(u_i(c))\ge5$. If $U=0$, then $u_i(A)=u_i(T)>0$, so $h>0$, and every candidate in $A$ gives voter $i$ utility at most $h$. Since $u_i(A)\ge4h$, at least four candidates in $A$ give her positive utility, and \Cref{lem:completion-strict} charges her at least $5/4$ for each of them, so again $Q_i(A)\ge5$. In both cases, $\pi_i(T)\ge Q_i(A)/\gamma\ge5/\gamma>1$.
\end{proof}

\subsection{The Construction and Its Prices}\label{sec:cost-construction}

We now prove \Cref{lem:completion} by carrying out the construction described above. The four steps establish a fractional selection, round it, bound the accumulated prices, and prove the guarantee for each voter. In \Cref{sec:strict-four}, we modify the construction to prove \Cref{lem:completion-strict}. The constant $L_*=197/40$ supports both \Cref{thm:four,thm:main}.

\subsubsection{One Fractional Selection}

Fix a candidate set $D$, a budget $0<A\le\cost(D)$, nonnegative weights $\omega_i$ of total $\nu$, and $\tau=5/2$. For $s\ge0$ define
$$
v_i^s(c)=\begin{cases}1-e^{-u_i(c)/s},&s>0,\\
\one\{u_i(c)>0\},&s=0.
\end{cases}
$$
For each fixed utility, this is continuous in $s$, including at zero. Write
$$
P_A=\left\{x\in[0,1]^D:\sum_{c\in D}\cost(c)x_c=A\right\}.
$$
This set is nonempty, compact, and convex. For example, setting every coordinate to $A/\cost(D)$ gives a point in $P_A$.

\begin{lemma}\label{lem:phase}
There exist $x\in P_A$ and scales $s_i\ge0$ such that
\begin{align}
z_i:=\sum_cx_cv_i^{s_i}(c)&=\tau&&\text{if }s_i>0,\label{eq:phase-calibration}\\
z_i&\le\tau&&\text{if }s_i=0,\notag\\
\sum_i\omega_i v_i^{s_i}(c)&\le\frac{\nu\tau}{A}\cost(c)&&\text{if }x_c<1.
\label{eq:phase-load}
\end{align}
\end{lemma}
\begin{proof}
We use the following direct consequence of Brouwer's fixed-point theorem. For a nonempty compact convex set $\mathcal K$ and continuous vector field $\Gamma:\mathcal K\to\R^d$, some $y\in\mathcal K$ satisfies $\langle \Gamma(y),z-y\rangle\le0$ for every $z\in\mathcal K$. Indeed, the continuous map $y\mapsto\Pi_{\mathcal K}(y+\Gamma(y))$ has a fixed point, where $\Pi_{\mathcal K}$ is Euclidean projection. At a fixed point, the optimality inequality for the projection gives exactly the claimed inequality. This does not require monotonicity of $\Gamma$.

Let $L_i=1+\sum_{c\in D}u_i(c)/\tau$. Apply this fact to
$$
\mathcal K=P_A\times\prod_i[0,L_i],\qquad
\Gamma(x,s)=\left(\left(\sum_i\omega_i v_i^{s_i}(c)\right)_{c\in D},
(z_i-\tau)_{i\in N}\right).
$$
At $s_i=L_i$, the inequality $1-e^{-a}\le a$ and $x_c\le1$ give
$$
z_i\le\frac{\sum_{c\in D}u_i(c)}{L_i}<\tau.
$$
Decreasing just that scale would make the inner product positive, so an upper endpoint is impossible. Varying one scale in either direction gives $z_i=\tau$ when $0<s_i<L_i$. At $s_i=0$, increasing that scale gives $z_i\le\tau$. This proves \Cref{eq:phase-calibration} and the inequality at scale zero.

Holding the scales fixed shows that $x$ maximizes $\sum_cx_c L_c$ over $P_A$, where $L_c=\sum_i\omega_i v_i^{s_i}(c)$. If $x_c<1$ and $x_d>0$, we may transfer a sufficiently small amount of cost from $d$ to $c$. More precisely, increase $x_c$ by $\epsilon/\cost(c)$ and decrease $x_d$ by $\epsilon/\cost(d)$. Optimality then gives $L_c/\cost(c)\le L_d/\cost(d)$. For $d=c$ this inequality is an equality. Multiply it by $\cost(d)x_d$ and sum over $d$ to obtain
$$
A\frac{L_c}{\cost(c)}\le\sum_d x_dL_d
=\sum_i\omega_i z_i\le\nu\tau.
$$
This proves \Cref{eq:phase-load}.
\end{proof}

\subsubsection{Rounding and the Remaining Budget}

Set $\rho=57/197$ and $\eta=e^{-5/2}$. We will use the two inequalities
\begin{equation}\label{eq:cost-constants}
\eta<\frac{2\rho}{7},\qquad \frac72+L_*\rho=L_*.
\end{equation}
For completeness, the first follows without numerical approximation from
$$
e^{5/2}>\sum_{j=0}^7\frac{(5/2)^j}{j!}
=\frac{1565159}{129024}>\frac{121}{10}>\frac{1379}{114}
=\frac7{2\rho}.
$$
The second is the identity $7/2+57/40=197/40$.

\begin{lemma}\label{lem:phase-round}
Suppose $K>0$, $\nu>0$, and $\cost(D)>5K/7$. Apply \Cref{lem:phase} with $A=5K/7$. Its fractional selection can be rounded to a set $O\subseteq D$ that contains every $c$ with $x_c=1$ and satisfies $\cost(O)<K$. Set
\[
\omega_i'=\begin{cases}\omega_i e^{-u_i(O)/s_i},&s_i>0,\\0,&s_i=0,
\end{cases}
\qquad \nu'=\sum_i\omega_i',\qquad K'=K-\cost(O).
\]
Then
\begin{equation}\label{eq:cost-reduction}
\frac{\nu'}{K'}<\rho\frac\nu K.
\end{equation}
Every candidate outside $O$ satisfies
\begin{equation}\label{eq:cost-phase-load}
\sum_i\omega_i v_i^{s_i}(c)\le\frac{7\nu}{2K}\cost(c).
\end{equation}
\end{lemma}
\begin{proof}
Keep the scales fixed and consider, on the entire cube $[0,1]^D$, the functions
$$
\Psi(y)=\sum_{i:s_i>0}\omega_i\prod_{c\in D}(1-y_cv_i^{s_i}(c)),\qquad
H(y)=\Psi(y)+\rho\frac\nu K\sum_{c\in D}\cost(c)y_c.
$$
Using $1-a\le e^{-a}$ in each factor and \Cref{eq:phase-calibration}, we obtain
$$
\Psi(x)\le\sum_{i:s_i>0}\omega_i
e^{-\sum_c x_cv_i^{s_i}(c)}
\le\eta\nu.
$$
Consequently, \Cref{eq:cost-constants} gives
\begin{equation}\label{eq:joint-potential}
H(x)\le\nu\left(\eta+\frac{5\rho}{7}\right)<\rho\nu.
\end{equation}

With all other coordinates fixed, $H$ is affine in any one coordinate. Thus, if that coordinate is fractional, at least one of its endpoints $0,1$ has value no larger than its current value. Replace the coordinate by such an endpoint and continue. After at most $|D|$ steps, every coordinate is integral. Keep all initially integral coordinates fixed throughout. Let $O$ be the resulting set. The upper bound on $H$ controls the change in cost during rounding.

At the final point,
$$
\Psi(\one_O)=\sum_{i:s_i>0}\omega_i
\prod_{c\in O}e^{-u_i(c)/s_i}
=\nu'.
$$
Therefore \Cref{eq:joint-potential} implies
\begin{equation}\label{eq:rounded-potential}
\nu'+\rho\frac\nu K\cost(O)<\rho\nu.
\end{equation}
Since $\nu'\ge0$ and $\rho\nu/K>0$, we have $\cost(O)<K$. Subtracting the cost term in \Cref{eq:rounded-potential} and dividing by $K'=K-\cost(O)>0$ proves \Cref{eq:cost-reduction}. Every initially saturated coordinate remains selected, so a candidate outside $O$ had $x_c<1$. Substituting $A=5K/7$ and $\tau=5/2$ into \Cref{eq:phase-load} proves \Cref{eq:cost-phase-load}.
\end{proof}

\subsubsection{The Recursion and Total Candidate Prices}

A call $\Comp(D,\omega,K)$ is defined for $K>0$. If all weights vanish, it returns the empty committee. If the weights do not all vanish but $\cost(D)\le5K/7$, it returns $D$. In every other case, apply \Cref{lem:phase,lem:phase-round}, select $O$, and recurse on $D\setminus O$ with weights $\omega'$ and budget $K'=K-\cost(O)$. Return $O$ together with the child's output.

The remaining budget is strictly positive by \Cref{lem:phase-round}. To prove termination, use the nonnegative integer $|D|+|\{i:\omega_i>0\}|$. If $O$ is nonempty, the first term decreases, and the second cannot increase. If $O$ is empty, a voter with positive scale retains her entire weight. At least one voter of positive weight must then have scale zero: otherwise $\nu'=\nu$ and $K'=K$, contradicting \Cref{eq:cost-reduction} because $\rho<1$. Such a voter's weight becomes zero, so the second term decreases. The integer measure therefore decreases in every recursive call. The procedure terminates, and induction on this measure proves that its final committee has cost at most $K$. Indeed, a terminal committee is feasible, and in a nonterminal call the child's cost is at most $K'=K-\cost(O)$.

Define $Q_i(c)$ only for candidates outside a call's final committee. A call with zero total weight assigns $Q_i(c)=0$. A call selecting all of $D$ has no outside candidates. In every other call, set
$$
Q_i(c)=\omega_i v_i^{s_i}(c)+Q_i^{\mathrm{child}}(c).
$$
An outside candidate is not selected in the current phase or by its child, so the child price is well-defined.

\begin{lemma}\label{lem:column}
For a call with positive total weight $\nu$ and budget $K>0$, every candidate $c$ outside its final committee satisfies $\sum_iQ_i(c)<L_*\nu\cost(c)/K$.
\end{lemma}
\begin{proof}
Induct on the integer measure used to prove termination. If the call selects all of $D$, there is no outside candidate. Otherwise \Cref{eq:cost-phase-load} bounds the current phase's total price. Apply induction to the child if its total weight is positive. If its weight is zero, its prices are zero, so the same weak upper bound remains valid. Using \Cref{eq:cost-reduction,eq:cost-constants}, we get
\begin{align*}
\sum_iQ_i(c)&\le\frac{7\nu}{2K}\cost(c)
+L_*\frac{\nu'}{K'}\cost(c)\\
&<\left(\frac72+L_*\rho\right)\frac\nu K\cost(c)
=L_*\frac\nu K\cost(c).
\end{align*}
Strictness follows from $\nu>0$ and $\cost(c)>0$, including when the child has zero weight.
\end{proof}

\subsubsection{The Inequality for One Voter}

\begin{lemma}\label{lem:sequence}
For finite nonnegative sequences $\ell_1,\ldots,\ell_d$ and $q_1,\ldots,q_d$, let $R_t=\sum_{j\le t}\ell_jq_j$ and $R_0=0$. Then
\[
\sum_{t=1}^d e^{-R_{t-1}}(1-e^{-q_t})+e^{-R_d}
\ge f\left(\sum_{t=1}^d\ell_t\right),
\qquad f(z)=\min\{1,2/(1+z)\}.
\]
\end{lemma}
\begin{proof}
We induct on the length. The left-hand side is one for an empty sequence. For its first term put $\ell=\ell_1$, $x=e^{-q_1}\in(0,1]$, $y=\sum_{t=2}^d\ell_t$, and $p=f(y)$. The induction hypothesis reduces the claim to
\begin{equation}\label{eq:sequence-step}
1-x+px^\ell\ge f(\ell+y).
\end{equation}
If $\ell=0$, the left side is at least $p$. Assume $\ell>0$ and include the limiting endpoint $x=0$ when minimizing.

If $\ell+y\le1$, then $p=1$, $\ell\le1$, and $x^\ell\ge x$, proving the claim. Suppose $y<1<\ell+y$. Again $p=1$. For $\ell\le1$ the previous bound suffices. For $\ell>1$, differentiation gives the minimum
$$
1-\left(1-\frac1\ell\right)\ell^{-1/(\ell-1)}.
$$
The inequalities $\log\ell/(\ell-1)\ge1/\ell\ge\log(1+1/\ell)$ imply $\ell^{-1/(\ell-1)}\le\ell/(\ell+1)$. Thus the minimum is at least $2/(\ell+1)$, which is at least $2/(\ell+y+1)$.

It remains that $y\ge1$, so $p=2/(1+y)\le1$ and the target is $p/(1+p\ell/2)$. If $\ell\le1$, then
$$
1-x+px^\ell-p=(1-p)(1-x)+p(x^\ell-x)\ge0.
$$
If $\ell>1$ but $p\ell\le1$, the derivative is $-1+p\ell x^{\ell-1}\le0$, so the minimum is again $p$. Both bounds suffice.

Finally, suppose $t=p\ell>1$, with $\ell\ge t$. Differentiation gives the minimum $G=1-(\ell-1)t^{-1/(\ell-1)}/\ell$. Since $e^{-z}\le1/(1+z)$ and $\log t\ge1-1/t$,
$$
t^{-1/(\ell-1)}\le\frac{\ell-1}{\ell-1+\log t}
\le\frac{(\ell-1)t}{\ell t-1}.
$$
Consequently,
$$
G\ge\frac{(2\ell-1)t-\ell}{\ell(\ell t-1)}
\ge\frac{2t}{\ell(t+2)}=\frac{p}{1+p\ell/2}.
$$
For the second comparison, clearing positive denominators leaves $\ell(3t-2)-t^2\ge2t(t-1)>0$. This proves \Cref{eq:sequence-step} in every case.
\end{proof}

\begin{proof}[Proof of \Cref{lem:completion}]
The case $\nu=0$ is immediate with $Z=\varnothing$ and all prices zero. Otherwise use the recursive construction above. Its output $Z$ has cost at most $K$, and \Cref{lem:column} proves the upper bound on each candidate's total price. Fix an outside candidate $c$ and voter $i$. If $u_i(c)=0$ or the initial $\omega_i=0$, the individual lower bound is immediate. Hence suppose both are positive.

Follow the successive calls until this voter's weight becomes zero. Such a call must occur. Indeed, multiplying a positive weight by $e^{-u_i(O)/s_i}$ at a positive scale leaves it positive. The finite recursion must terminate either with zero total weight or by selecting every remaining candidate. The latter is impossible on this branch because $c$ remains outside $Z$. Thus some phase sets this voter's weight to zero, and the first such phase has scale zero.

Index the preceding phases, all of which have positive scale for voter $i$, by $t=1,\ldots,d$, and set
$$
\ell_t=\frac{u_i(O_t)}{u_i(c)},\qquad q_t=\frac{u_i(c)}{s_{it}},\qquad
R_t=\sum_{j\le t}\ell_jq_j.
$$
The ratio of her weight at the start of phase $t$ to its initial value is $e^{-R_{t-1}}$. Her contribution to $Q_i(c)/\omega_i$ in that phase is therefore $e^{-R_{t-1}}(1-e^{-q_t})$. In the next phase her scale is zero. Because $u_i(c)>0$, her transformed value for $c$ is one, contributing $e^{-R_d}$ before her weight vanishes. This also covers $d=0$, when her first scale is zero.

Selected sets in different phases are disjoint and contained in $Z$, so $\sum_{t=1}^d\ell_t\le u_i(Z)/u_i(c)$. Apply \Cref{lem:sequence} and use that $f$ is nonincreasing to obtain
$$
\frac{Q_i(c)}{\omega_i}
\ge f\left(\sum_{t=1}^d\ell_t\right)
\ge f\left(\frac{u_i(Z)}{u_i(c)}\right)
=g_{u_i(Z)}(u_i(c)).
$$
This proves the remaining inequality in \Cref{eq:completion}.
\end{proof}

\subsubsection{Voters Who Receive Nothing}\label{sec:strict-four}

We now prove \Cref{lem:completion-strict}. Only voters who receive zero utility from the final committee need a higher price. In the construction above, a voter at scale zero pays her current weight for every candidate she values and then loses all of her weight, even if the phase selects none of these candidates. We let such a voter keep part of her weight in that case, so that she continues to pay in later phases. To retain the calibration of \Cref{lem:phase}, we allow negative scales, which raise her transformed values by a factor of at most $\lambda=5/4$.

For $s>0$ we keep $v_i^s(c)=1-e^{-u_i(c)/s}$, and for $-1\le s\le0$ we put
$$
v_i^s(c)=a(s)\one\{u_i(c)>0\},\qquad a(s)=1-(\lambda-1)s.
$$
As $s$ decreases from $0$ to $-1$, the factor $a(s)$ increases from $1$ to $\lambda$. The transformed values are continuous in $s$, including at $s=0$. We go through the four steps of the construction in turn.

\emph{Fractional selection.} \Cref{lem:phase} holds with scales in $[-1,L_i]$ in place of $[0,L_i]$, where the calibration now reads $z_i=\tau$ if $s_i>-1$ and $z_i\le\tau$ if $s_i=-1$. Indeed, its proof uses only the continuity of the transformed values in the scale: at a scale in $(-1,L_i)$, varying it in either direction gives $z_i=\tau$; at $s_i=-1$, increasing it gives $z_i\le\tau$; and $s_i=L_i$ is impossible as before. The load bound \Cref{eq:phase-load} uses only $z_i\le\tau$ and the optimality of $x$, so it continues to hold.

\emph{Rounding.} At a positive scale, voter $i$'s weight is updated as in \Cref{lem:phase-round}. At a scale $s_i\le0$, write $a_i=a(s_i)$, and give her the remaining weight
$$
\omega'_i=\begin{cases}\omega_i(1-a_i/\lambda),&u_i(O)=0,\\0,&u_i(O)>0.\end{cases}
$$
A voter at scale $-1$ thus leaves the construction as before, whereas a voter at a scale in $(-1,0]$ keeps a positive fraction of her weight if the phase selects none of the candidates she values. \Cref{lem:phase-round} continues to hold. To see this, add to $\Psi(y)$ the term $\omega_i(1-a_i/\lambda)\prod_{c:u_i(c)>0}(1-y_c)$ for every voter with $s_i\le0$. At the rounded point, this term equals $\omega'_i$, so $\Psi(\one_O)=\nu'$ as before. At the fractional point $x$, the term vanishes if $s_i=-1$. Otherwise, calibration gives $\sum_{c:u_i(c)>0}x_c=\tau/a_i$, and since $1\le a_i\le\lambda$,
$$
\omega_i\Bigl(1-\frac{a_i}\lambda\Bigr)\prod_{c:u_i(c)>0}(1-x_c)
\le\omega_i\Bigl(1-\frac{a_i}\lambda\Bigr)e^{-\tau/a_i}
\le\omega_i\Bigl(1-\frac1\lambda\Bigr)e^{-\tau/\lambda}
=\frac{e^{-2}}5\,\omega_i<e^{-5/2}\omega_i.
$$
Thus $\Psi(x)\le e^{-5/2}\nu$ still holds. The new terms are affine in each coordinate, so the rounding argument proves \Cref{eq:cost-reduction,eq:cost-phase-load} without further changes.

\emph{Recursion and total prices.} A phase may now select no candidate while every voter keeps a positive weight, so the recursion need not terminate. We run it with the same stopping conditions for as long as it continues, possibly for infinitely many phases, and let $Z$ be the union of all selected sets. Each phase selects a set of cost less than its remaining budget, so $\cost(Z)\le K$. Since there are finitely many candidates, only finitely many phases select candidates. As before, voter $i$'s price $Q_i(c)$ for a candidate $c\notin Z$ is the sum of her charges $\omega_iv_i^{s_i}(c)$ over all phases, with her current weight in each phase. Write $\nu_j$ and $K_j$ for the total weight and the remaining budget after $j$ phases. By \Cref{eq:cost-reduction}, $\nu_j/K_j<\rho^j\nu/K$ for every $j\ge1$ for which the $j$th phase takes place; in particular, $\nu_j<\rho^j\nu$, so the total weight tends to zero. By \Cref{eq:cost-phase-load}, the total price of every $c\notin Z$ is at most
$$
\sum_{j\ge0}\frac72\cdot\frac{\nu_j}{K_j}\cost(c)<\frac72\sum_{j\ge0}\rho^j\,\frac\nu K\cost(c)=L_*\frac\nu K\cost(c).
$$
The inequality is strict: if a second phase takes place, its term is strictly smaller than the corresponding term of the geometric series, and otherwise the sum consists of the first term alone.

\emph{The inequality for one voter.} Fix $c\notin Z$ and a voter $i$ with $u_i(c)>0$ and positive initial weight. She eventually has a nonpositive scale. Otherwise, every phase multiplies her weight by $e^{-u_i(O)/s_i}>0$. If the recursion stops, it does so either because all weights vanish, which is impossible for her, or because it selects all remaining candidates, which is impossible because $c\notin Z$. If it does not stop, then from some phase on no candidate is selected, and her weight stays constant and positive, contradicting $\nu_j\to0$. In her first phase with a nonpositive scale, she pays at least her current weight for $c$, because $a_i\ge1$. Her charges in the preceding phases, all at positive scales, are the same as in the proof of \Cref{lem:completion}, so \Cref{lem:sequence} gives $Q_i(c)\ge\omega_ig_{u_i(Z)}(u_i(c))$ as before. Together with the bound on total prices, this proves \Cref{eq:completion}.

Finally, suppose that $u_i(Z)=0$. Then every phase in which she has a positive scale leaves her weight unchanged, because it selects no candidate she values. In every phase in which she has a nonpositive scale and enters with weight $\omega$, she pays $a_i\omega$ for $c$, and her weight drops to $\omega(1-a_i/\lambda)$; her charge is thus $\lambda$ times the decrease of her weight. Her weight tends to zero, by the same case distinction as above, so these decreases sum to her initial weight $\omega_i$. Her total charge for $c$ is therefore at least $\lambda\omega_i=\frac54\omega_i$. This proves \Cref{lem:completion-strict}.
\section{Combining the Constructions}\label{sec:simultaneous}

We now prove \Cref{thm:main}, which we restate, by combining ordered harmonic entropy with the construction of \Cref{sec:proposed}.

\thmmain*

Starting from the committee selected by ordered harmonic entropy, we select further candidates with the remaining budget. By \Cref{lem:exact-droop}, the extended committee remains in the additament core+, so the remaining issue is to obtain $6$-Lindahl1 prices. Two properties of ordered harmonic entropy make this possible. First, a refinement of the removal argument in \Cref{subsec:exact-removal} bounds the budget that the rule leaves unspent in terms of the money that the voters have spent (\Cref{subsec:sim-budget}). Second, the gain in ordered harmonic entropy from adding a candidate supplies part of each voter's individual price (\Cref{subsec:sim-prices}). \Cref{subsec:sim-proof} combines these prices with those of \Cref{lem:completion-strict}.

\subsection{The Budget Left by Ordered Harmonic Entropy}\label{subsec:sim-budget}

Let $W_0$ be the committee selected by the ordered harmonic entropy rule, with its stable payment system $p_i(c),r_i$ with reserve sizes $\bar a_i(W_0)$, and write $q_c=q\cdot\cost(c)$. Voter $i$ spends $p_i(W_0)=\sum_{c\in W_0}p_i(c)=1-r_i$. Define
$$
\beta_i=\min\{1,2p_i(W_0)\},\qquad d_i=1-\beta_i=(2r_i-1)_+.
$$
The weight $d_i$ is the part of voter $i$ that still needs representation: it is zero once she spends at least half of her money, and one if she spends nothing. The following lemma shows that the budget left by $W_0$ suffices for these weights.

\begin{lemma}\label{lem:release}
The committee $W_0$ satisfies $\sum_{c\in W_0}q_c\le\sum_i\beta_i$. Consequently, for the remaining budget $K=b-\cost(W_0)$ and the total weight $\nu=\sum_id_i$, we have $\nu\le(n/b)K$.
\end{lemma}

The proof refines the removal argument of \Cref{subsec:exact-removal}. Suppose that $W_0$ uses more of the budget. Voters who spent at least half of their money can spend their reserves as in \Cref{lem:exact-extend}, so removing a suitable candidate $d$ costs each of them at most her amount for $d$. A voter who spent less than half of her money cannot afford this. Instead, we show that removing $d$ costs her at most twice her payment for $d$. If $d$ is not fully funded, her payment for it is her full offer $\sigma_iu_i(d)$. Since this payment is less than her reserve $\sigma_i\bar a_i(W_0)$, she values $d$ less than her favorite unselected candidate, and this candidate keeps her ratio low while $d$ is removed.

\begin{proof}[Proof of \Cref{lem:release}]
Write $t_i=p_i(W_0)$ for the amount that voter $i$ spends, partition the voters into $N_H=\{i:t_i\ge1/2\}$ and $N_L=N\setminus N_H$, and for $c\in W_0$ write $P_H(c)=\sum_{i\in N_H}p_i(c)$ and $P_L(c)=\sum_{i\in N_L}p_i(c)$. Then $\sum_i\beta_i=|N_H|+2\sum_{i\in N_L}t_i$. Suppose, to obtain a contradiction, that $\sum_{c\in W_0}q_c>|N_H|+2\sum_{i\in N_L}t_i$. Let $U$ be the set of candidates $c\in W_0$ with $s_c=q_c-2P_L(c)-P_H(c)>0$. Since $\sum_cP_H(c)=\sum_{i\in N_H}t_i$ and $\sum_cP_L(c)=\sum_{i\in N_L}t_i$, dropping the nonpositive terms gives
$$
\sum_{c\in U}s_c\ge\sum_{c\in W_0}\bigl(q_c-2P_L(c)-P_H(c)\bigr)>|N_H|-\sum_{i\in N_H}t_i=\sum_{i\in N_H}r_i.
$$
Every $c\in U$ is underfunded, since $P_H(c)+P_L(c)<q_c-P_L(c)\le q_c$. By the first part of the proof of \Cref{lem:exact-extend}, every voter therefore pays $p_i(c)=\sigma_iu_i(c)$ for every $c\in U$.

\emph{Voters who spent at least half.} Starting from the payments, let only the voters in $N_H$ raise their amounts for the candidates in $U$ as in the proof of \Cref{lem:exact-extend}, except that a candidate $c$ stops receiving increases once the amounts of $N_H$ for it total $q_c-2P_L(c)$. The reserves of $N_H$ total less than $\sum_{c\in U}s_c$, so some candidate $d\in U$ ends with
$$
\widehat P_H(d)+2P_L(d)<q_d,\qquad\text{where }\widehat P_H(d)=\sum_{i\in N_H}\widehat p_i(d).
$$
As in \Cref{lem:exact-extend}, clipping the raised amounts at ratio $\sigma_i$ gives back the payments, every voter in $N_H$ who values $d$ has spent her entire reserve, and her amount per unit of utility is highest for $d$. \Cref{lem:exact-removal-cost} therefore bounds her loss from removing $d$ without additions by $\widehat p_i(d)$, and the argument in the proof of \Cref{prop:exact-feasible} bounds her final offer for $d$ by $\widehat p_i(d)$.

\emph{Voters who spent less than half.} We show that both the loss from removing $d$ and the final offer for $d$ are at most $2p_i(d)$ for every voter $i\in N_L$. Fix such a voter, omit her index, and write $a=\bar a_i(W_0)$, $v=u(d)$, and $\sigma=r/a$. If $v=0$, both quantities are zero. Otherwise, $p(d)=\sigma v$ because $d$ is underfunded, and $p(d)\le t<r=\sigma a$ because she spends less than half of her money. Hence $v<a$, so her favorite unselected candidate gives her more utility than $d$. We run the removal of \Cref{subsec:exact-removal} with her payments as amounts on $W_0-d$ and with the amount $1-\sum_{c\in W_0-d}p(c)=r+p(d)$ on $d$. Her amounts then total one, $d$ has her highest ratio, and her amounts for candidates she values at zero vanish, so \Cref{lem:exact-removal-cost,lem:exact-removal-addition} apply. Her ratio function $\psi$ from \Cref{eq:exact-removal-rate} satisfies
$$
(x+v)\psi(x)+\sum_{c\in W_0-d}\min\set*{p(c),u(c)\psi(x)}=1\qquad(x\ge0),
$$
and $\psi(a)=\sigma$, because substituting $\sigma$ gives $a\sigma+\sigma v+\sum_{c\in W_0-d}p(c)=r+p(d)+\sum_{c\in W_0-d}p(c)=1$. For reserve sizes of at least $a$, her ratios therefore agree with her original ratios, so $\Phi(0)$ is her ordered harmonic entropy for $W_0$. The left-hand side of the displayed equation also shows that $(x+v)\psi(x)=1-\sum_{c\in W_0-d}\min\{p(c),u(c)\psi(x)\}$ is nondecreasing in $x$, since $\psi$ is decreasing. With $x=a-v$ and $x=a$, this gives
\begin{equation}\label{eq:release-shift}
a\psi(a-v)\le(a+v)\psi(a).
\end{equation}

Consider first the loss from removing $d$ without additions. The first entry of her list has value $a>v$. In the expression for the loss in the proof of \Cref{lem:exact-removal-cost}, this entry contributes $a(\psi(a-v)-\psi(a))$. As in that proof, every later entry of value at least $v$ contributes at most $v$ times the decrease of $\psi$ over its interval, and these contributions telescope, together with the term for the removed part of $d$, to at most $v\psi(a)$. By \Cref{eq:release-shift}, the loss is therefore at most
$$
a\bigl(\psi(a-v)-\psi(a)\bigr)+v\psi(a)\le2v\psi(a)=2p(d).
$$

Now consider her final offer for $d$, when other candidates may be added during the removal; additions only lower her ratio function. If some unselected candidate of value $a$ is never added, it is the first entry of her final list, so her final offer for $d$ is at most $v\psi(a-v)\le v(a+v)\psi(a)/a\le2v\sigma=2p(d)$ by \Cref{eq:release-shift} and $v<a$. Otherwise, consider the first addition of a candidate of value $a$, which happens at some removed utility $\zeta_0\le v<a$. Every entry of her list at that time is at most $a$, so the quantity $t_c$ in \Cref{eq:exact-moving-shift} is at most $a$, and \Cref{eq:exact-moving-shift} at $t=0$ shows that her ratio function just after this addition takes the value $\psi'(a)\le\psi(a)=\sigma$ at zero, where $\psi'$ is her ratio function just before the addition. Later additions only lower her ratio function, so her final offer for $d$ is at most $v\sigma=p(d)$.

\emph{Conclusion.} Now remove $d$ gradually and add every candidate whose offers reach its cost, exactly as in the proof of \Cref{prop:exact-feasible}, with the amounts described above. On every remaining candidate of $W_0$, the amounts still total at most $q_c$: the voters in $N_L$ use their payments, and the amounts of $N_H$ were raised only up to $q_c-2P_L(c)$. Every added candidate receives amounts totaling its cost. The final offers for $d$ total at most $\widehat P_H(d)+2P_L(d)<q_d$, and the offers for every other unselected candidate total at most its cost, so the resulting pair is eligible. By \Cref{lem:exact-removal-addition}, the gain from each addition persists until the removal is complete, so the additions pay for their costs in the ordered score. The loss from the removal itself is at most $\widehat P_H(d)+2P_L(d)<q_d$, whereas removing $d$ saves $q_d$. The ordered score therefore increases, contradicting the maximality of $W_0$. Hence $\sum_{c\in W_0}q_c\le\sum_i\beta_i$, and finally
$$
\nu=n-\sum_i\beta_i\le n-\sum_{c\in W_0}q_c=\frac nb\bigl(b-\cost(W_0)\bigr)=\frac nbK.
$$
\end{proof}

\subsection{Individual Prices for the Extended Committee}\label{subsec:sim-prices}

If $\nu>0$, apply \Cref{lem:completion-strict} to $C\setminus W_0$ with budget $K$ and weights $d_i$, obtaining a committee $Z$ and prices $Q_i(c)$. If $\nu=0$, which by \Cref{lem:release} includes the case $K=0$, set $Z=\varnothing$ and $Q_i(c)=0$. Put $W=W_0\cup Z$, and extend each $Q_i$ by zero on $W$. The added candidates cost at most $K$, so $\cost(W)\le b$. For unit costs, we will also want to enlarge $Z$ within the remaining budget. Such an enlargement preserves \Cref{eq:completion} and the bound of \Cref{lem:completion-strict} for the candidates that remain outside, because $g_U(t)$ is nonincreasing in $U$, and a voter who receives nothing from the enlarged set also receives nothing from $Z$.

A voter's price for a proposal will consist of her payments for $W_0$, of her prices from the construction, and of her gains from adding candidates to $W_0$. For a candidate $c\notin W$, let $\Delta^{\mathrm{ord}}_i(c)$ be the increase in voter $i$'s ordered harmonic entropy when $c$ is added to $W_0$, every voter uses her offer for $c$ as her amount for it, and the amounts are clipped, as in the proof of \Cref{prop:exact-slack}. We define
\begin{equation}\label{eq:Pi}
P_i(c)=\begin{cases}
p_i(c),&c\in W_0,\\
0,&c\in Z,\\
\Delta^{\mathrm{ord}}_i(c),&c\notin W.
\end{cases}
\end{equation}
By \Cref{lem:exact-add}, $\Delta^{\mathrm{ord}}_i(c)$ is at least voter $i$'s offer for $c$. The next lemma gives a stronger bound for a voter who could block $W$ alone at factor six.

\begin{lemma}\label{lem:joint-prices}
The prices in \Cref{eq:Pi} satisfy $\sum_iP_i(c)\le q_c$ for every candidate $c$. If $u_i(T)>u_i(W)$ and $u_i(T)\ge6(u_i(W)+a_i(W,T))$, then $P_i(T)>(27/8)\beta_i$, where $P_i(T)=\sum_{c\in T}P_i(c)$.
\end{lemma}
\begin{proof}
For $c\in W_0$, the first claim is \labelcref{property:overfunded_insiders}, and for $c\in Z$ it is immediate. For $c\notin W$, the offers for $c$ total at most $q_c$ by stability. As in the proof of \Cref{prop:exact-slack}, adding $c$ with these offers as amounts and clipping gives an eligible pair for $W_0+c$. Its ordered score is the score of $W_0$ plus $\sum_i\Delta^{\mathrm{ord}}_i(c)-q_c$, so the maximality of $W_0$ gives $\sum_i\Delta^{\mathrm{ord}}_i(c)\le q_c$.

For the individual bound, fix a voter $i$, and write $a=\bar a_i(W_0)$, $t=p_i(W_0)$, and $r=r_i=1-t$. We measure her utilities in units of $a$, writing $\widetilde u=u_i/a$, $U=\widetilde u(W_0)$, and $V=\widetilde u(Z)$. Her money-per-utility ratio in these units is $\widetilde\sigma(s)=a\sigma_i(as)$, so that $\widetilde\sigma(1)=a\sigma_i=r$. By \labelcref{property:money-per-utility}, $p_i(c)\le r\widetilde u(c)$ for every $c\in W_0$; in particular, $t\le rU$.

\emph{The gain from one candidate.} Consider a candidate $c\notin W$ with $v=\widetilde u(c)>0$; note $v\le1$. Let $w_1=1\ge w_2\ge\cdots$ be her normalized list for $W_0$, including the phantom entry, let $s_\ell=w_1+\cdots+w_\ell$, and let $j$ be the position of $c$. By the calculation before \Cref{lem:exact-add},
$$
\Delta^{\mathrm{ord}}_i(c)=v\widetilde\sigma(s_j)+\sum_{\ell<j}w_\ell\bigl(\widetilde\sigma(s_\ell)-\widetilde\sigma(s_\ell+v)\bigr)\ge rv.
$$
We obtain a second bound by keeping the term of her favorite unselected candidate and estimating the remaining terms by an integral. Put $G_v(s)=\widetilde\sigma(s)-\widetilde\sigma(s+v)$, which is nonnegative and nonincreasing by convexity. If $j\ge2$, the summand for $\ell=1$ equals $G_v(1)$. For $2\le\ell<j$, the summand $w_\ell G_v(s_\ell)$ is at least $\int_{s_{\ell-1}+1}^{s_\ell+1}G_v(s)\,ds$, because this interval has length $w_\ell$ and starts at $s_{\ell-1}+1\ge s_\ell$. For the first term, put $x=s_{j-1}+1\ge s_j$. Since $\widetilde\sigma$ is decreasing and $\widetilde\sigma(s)\le1/s$ by \Cref{eq:exact-rate},
$$
v\widetilde\sigma(s_j)\ge\int_x^{x+v}\widetilde\sigma(s)\,ds=\int_x^\infty G_v(s)\,ds,
$$
where the equality uses $\int_M^{M+v}\widetilde\sigma(s)\,ds\le v/M\to0$. Summing these bounds gives
$$
\Delta^{\mathrm{ord}}_i(c)\ge G_v(1)+\int_2^\infty G_v(s)\,ds=\widetilde\sigma(1)-\widetilde\sigma(1+v)+\int_2^{2+v}\widetilde\sigma(s)\,ds.
$$
The maximum formula in the proof of \Cref{prop:clipping} bounds both terms. Taking all selected candidates in that maximum gives $\widetilde\sigma(s)\ge1/(s+U)$. Moreover, each ratio in the maximum at reserve size $a(1+v)$ equals the corresponding ratio at reserve size $a$ times $(1+\widetilde u(J))/(1+\widetilde u(J)+v)\le(1+U)/(1+U+v)$, so $\widetilde\sigma(1+v)\le r(1+U)/(1+U+v)$. Consequently,
\begin{equation}\label{eq:joint-gain}
\Delta^{\mathrm{ord}}_i(c)\ge v\left(\frac r{1+U+v}+\frac1{2+U+v}\right).
\end{equation}
If $j=1$, then $v=1$ and $\Delta^{\mathrm{ord}}_i(c)=\widetilde\sigma(1)=r$, and \Cref{eq:joint-gain} holds as well, because $r\ge1/(1+U)$ by \Cref{eq:rate-lower} implies $r/(2+U)+1/(3+U)\le r$.

\emph{Blocking alone is expensive.} Now suppose that $u_i(T)>u_i(W)$ and $u_i(T)\ge6(u_i(W)+a_i(W,T))$. Let $A=T\setminus W$ and $h=\max_{c\in A}\widetilde u(c)$. Then $\widetilde u(T)\ge6(U+V+h)$, and $h>0$, since otherwise every candidate in $T$ that voter $i$ values belongs to $W$, so that $\widetilde u(T)\le U+V=\widetilde u(W)$. Every $c\in A$ has normalized utility at most $h$, so both bounds give it the price at least $\mu\widetilde u(c)$, where
$$
\mu=\max\left\{r,\frac r{1+U+h}+\frac1{2+U+h}\right\}.
$$
Her payments for $W_0\cap T$ total at least $t-r\widetilde u(W_0\setminus T)$, and $\widetilde u(A)\ge5(U+V)+6h+\widetilde u(W_0\setminus T)$ because $\widetilde u(Z\cap T)\le V$. Since $\mu\ge r$, we obtain
$$
P_i(T)\ge t-r\widetilde u(W_0\setminus T)+\mu\widetilde u(A)\ge t+\mu\bigl(5(U+V)+6h\bigr).
$$
For $e\in\{1,2\}$, the function $(5U+6h)/(e+U+h)$ increases in $h\in[0,1]$ and in $U\ge0$, since the numerators of its partial derivatives are $6e+U$ and $5e-h$. Using $h>0$, $U\ge t/r$, and $t+r=1$, we conclude that
$$
P_i(T)>t+\frac{5t}{r}\left(\frac r{1+t/r}+\frac1{2+t/r}\right)=t\left(6+\frac{5r^2}{1+r}\right)\ge\frac{41}{12}\beta_i\ge\frac{27}8\beta_i.
$$
For the second inequality, if $t\le1/2$, then $\beta_i=2t$ and $r\ge1/2$, and since $r^2/(1+r)$ is increasing, the coefficient of $t$ is at least $6+5/6=41/6$. If $t\ge1/2$, then $\beta_i=1$ and $r\le1/2$, and $(1-r)(6+5r^2/(1+r))$ is decreasing in $r$ on $[0,1/2]$, because the derivative of $r^2/(1+r)$ is less than one there; its value at $r=1/2$ is $41/12$.
\end{proof}

\subsection{Completing the Proof}\label{subsec:sim-proof}

We combine the prices from $W_0$ and $Z$ before funding the selected candidates. The combined price of every candidate will be strictly below its cost at the Droop quota, which leaves room to fund the selected candidates.

\begin{proof}[Proof of \Cref{thm:main}]
If $\cost(C)\le b$, then $b^+=\infty$; take $W=C$ with all prices zero. Every deviation satisfies $u_i^C(y,z)\le u_i(C)y_i$, so no deviation blocks $C$, and no committee $T$ satisfies $u_i(T)>u_i(C)$, so $C$ is $6$-Lindahl1. Otherwise, choose budgets $B_j\in[b,b^+)$ increasing to $b^+$, and run the construction of this section at each of them; throughout, $q$, $W_0$, $K$, $Z$, and the prices refer to the budget $B_j$. These budgets have the same feasible committees as $b$. With unit costs and an integer budget $k\le m$, we enlarge $Z$ at every budget until $|W|=k$, as described in \Cref{subsec:sim-prices}; this is possible because $B_j\ge k$, and all bounds used below remain valid. Since there are finitely many pairs of committees, some pair $W_0\subseteq W$ occurs for infinitely many $j$; we restrict attention to these indices. By \Cref{lem:exact-droop}, $W$ is in the additament core+.

\emph{Preliminary prices.} Fix one of our indices $j$ with $B_j>(7559/7560)b^+$, and set $\widehat\pi_i(c)=(8/27)P_i(c)+(1/7)Q_i(c)$. For $c\notin W$, if $\nu>0$, \Cref{eq:completion} and $\nu\le(n/B_j)K$ give $\sum_iQ_i(c)<L_*(\nu/K)\cost(c)\le L_*q_c$, and the same weak bound holds if $\nu=0$. Together with \Cref{lem:joint-prices}, every candidate satisfies
\begin{equation}\label{eq:joint-slack}
\sum_{i\in N}\widehat\pi_i(c)\le\Bigl(\frac8{27}+\frac{L_*}{7}\Bigr)q_c=\frac{7559}{7560}\cdot\frac n{B_j}\cost(c)<\frac n{b^+}\cost(c).
\end{equation}
Each voter spends $\widehat\pi_i(W)=(8/27)p_i(W_0)\le8/27$ on $W$.

\emph{Blocking alone costs more than one.} Suppose that $u_i(T)>u_i(W)$ and $u_i(T)\ge6(u_i(W)+a_i(W,T))$, and let $A=T\setminus W$ and $h=a_i(W,T)$. If $u_i(W)>0$, then
$$
u_i(A)\ge5u_i(W)+6h>\frac72u_i(Z)+6h,
$$
and \Cref{lem:demand} with $r=7$, together with \Cref{eq:completion}, gives $Q_i(A)\ge7d_i$. If $u_i(W)=0$, then $u_i(Z)=0$, $u_i(A)=u_i(T)>0$, and $u_i(A)\ge6h$, so at least six candidates in $A$ give her positive utility. \Cref{lem:completion-strict} charges her at least $(5/4)d_i$ for each of them, so again $Q_i(A)\ge7d_i$. In both cases, \Cref{lem:joint-prices} gives
$$
\widehat\pi_i(T)>\frac8{27}\cdot\frac{27}{8}\beta_i+\frac17\cdot7d_i=1.
$$

\emph{Funding the committee.} Raise the prices of the selected candidates until each $c\in W$ has total price $(n/b^+)\cost(c)$, filling one candidate at a time using voters who spend less than one on $W$. This is possible because every selected candidate starts below its target by \Cref{eq:joint-slack}, and the targets total $(n/b^+)\cost(W)\le n$. Each voter still spends at most one on $W$, every unselected candidate keeps total price at most $(n/b^+)\cost(c)$, and since prices only increase, every committee with which a voter alone would block $W$ at factor six still costs her more than one. Thus $W$ is $6$-Lindahl1. Under approval preferences, \Cref{lem:relations} shows that $W$ satisfies core+.
\end{proof}

\section{Ordinal Reductions}\label{sec:ordinal}

We now prove \Cref{thm:lower,thm:undominated}, which explain why the constants two and four are natural targets beyond additive voting. An \emph{ordinal election} gives each voter a strict ranking $\succ_i$ of a finite nonempty set $C_0$ of candidates. For $H\subseteq C_0$ and $c\notin H$, let $S_H(c)=\{i\in N:c\succ_ih\text{ for every }h\in H\}$.

\begin{definition}[Undominated sets]\label{def:ordinal}
A nonempty $H\subseteq C_0$ is \emph{$\delta$-undominated} if $|S_H(c)|<\delta n$ for every $c\notin H$.
\end{definition}

The $1/2$-undominated sets are the Condorcet-winning sets, and the Condorcet dimension is the minimum cardinality of such a set \citep{CLRVW2025}.

The reductions replace each candidate by identical copies of cost one and use rapidly decreasing utilities to preserve each voter's ranking. Given an ordinal election, integers $r\ge2$ and $k\ge1$, and a number $L>1$, the \emph{$r$-copy election} with budget $k$ has $r$ copies of each candidate in $C_0$, each of cost one, and voter $i$ assigns utility $L^{1-\mathrm{rk}_i(c)}$ to each copy of $c$, where $\mathrm{rk}_i(c)$ is the rank of $c$ in $\succ_i$. These utilities are normalized. A committee of the $r$-copy election \emph{represents} the set of candidates with a copy in it. A proposal consisting of the copies of a candidate that is not represented is disjoint from the committee.

\begin{lemma}\label{lem:reduction}
Let $r\ge2$ and $k\ge r$ be integers, let $1\le\alpha<r$, and let $L>\alpha k/(r-\alpha)$. Fix the Hare or the Droop quota, and let $W$ be a feasible committee of the $r$-copy election with budget $k$ that is not blocked with allowances $a_i(W,T)$ at factor $\alpha$ by any affordable deviation $(S,T)$ in which $T$ consists of the $r$ copies of a candidate that $W$ does not represent. Then the set $H$ represented by $W$ is nonempty, $|H|\le k$, and for every $c\in C_0\setminus H$, the coalition $S_H(c)$ cannot afford $r$ candidates.
\end{lemma}
\begin{proof}
Since all costs are one, $|H|\le|W|\le k$. Suppose that, for some $c\notin H$, the coalition $S=S_H(c)$ can afford $r$ candidates, and let $T$ consist of the $r$ copies of $c$. For $i\in S$, let $v_i=L^{1-\mathrm{rk}_i(c)}$ be her utility for a copy of $c$. Every copy in $W$ is a copy of a candidate in $H$, which voter $i$ ranks below $c$, so its utility for her is at most $v_i/L$, and $u_i(W)\le kv_i/L$. Moreover, $u_i(T)=rv_i$ and $a_i(W,T)=v_i$. Since $L>\alpha k/(r-\alpha)\ge k/(r-1)$, we have $u_i(T)=rv_i>kv_i/L\ge u_i(W)$ and
$$
\alpha\bigl(u_i(W)+a_i(W,T)\bigr)\le\alpha\Bigl(1+\frac kL\Bigr)v_i<rv_i=u_i(T).
$$
Thus $(S,T)$ blocks $W$ with allowances $a_i(W,T)$ at factor $\alpha$, a contradiction. Finally, if $H$ were empty, then $S_H(c)=N$ for every candidate $c$. The grand coalition can afford $r$ candidates at the Hare quota because $r\le k$, and hence also at the Droop quota, so $H$ is nonempty.
\end{proof}

\thmlower*

\begin{proof}[Proof of \Cref{thm:lower}]
By \citep[Theorem~1]{Hex2026}, there is an ordinal election, say with $n$ voters, in which every set $H$ of $34$ candidates has an outsider $c$ with $|S_H(c)|>2.059275\,n/35$. Since $2.059275/35>2/34$, this election has no $2/34$-undominated set of $34$ candidates. Fix $1\le\alpha<2$ and $L>34\alpha/(2-\alpha)$, and suppose that some feasible committee $W$ of the $2$-copy election with budget $34$ is in the $\alpha$-justified additament core at the Hare quota. A coalition can afford two candidates at the Hare quota if and only if it contains at least $2n/34$ voters. By \Cref{lem:reduction}, the set $H$ represented by $W$ is nonempty, has at most $34$ elements, and satisfies $|S_H(c)|<2n/34$ for every $c\notin H$. Extending $H$ to a set of $34$ candidates can only shrink the sets $S_H(c)$, so this set is $2/34$-undominated, a contradiction. Hence the $\alpha$-justified additament core of the $2$-copy election at the Hare quota is empty. Since the proof uses only proposals disjoint from the committee, the same holds when only such proposals may block.
\end{proof}

\thmundominated*

\begin{proof}[Proof of \Cref{thm:undominated}]
Fix a positive integer $k$ and an ordinal election with at least $k$ candidates. If $k<4$, every set $H$ of $k$ candidates is $4/k$-undominated, because $|S_H(c)|\le n<4n/k$. Otherwise, choose $L>\alpha k/(4-\alpha)$. By the premise, the $4$-copy election with budget $k$ has a feasible committee $W$ in the $\alpha$-justified additament core at the Hare quota. A coalition can afford four candidates at the Hare quota if and only if it contains at least $4n/k$ voters. By \Cref{lem:reduction}, the set $H$ represented by $W$ is nonempty, has at most $k$ elements, and satisfies $|S_H(c)|<4n/k$ for every $c\notin H$. Extending $H$ to a set of $k$ candidates can only shrink the sets $S_H(c)$, so this set is $4/k$-undominated.
\end{proof}

\section{Discussion}\label{sec:discussion}

Our main result shows that, for additive utilities and arbitrary positive costs, a single unselected candidate suffices as an additament, and \Cref{ex:weak} shows that the strict preference in the blocking condition is needed for this. Requiring the additament to belong to the proposal changes the question substantially: a voter's favorite unselected candidate can prevent her from blocking with many proposals while belonging to none of them. For the justified additament core, a gap remains between the factor four of \Cref{thm:four} and the lower bound of two in \Cref{thm:lower}.

\begin{open}\label{open:better}
Does every election have a committee in the $\alpha$-justified additament core for some universal constant $\alpha<4$?
\end{open}
Even for unit costs, such an improvement at the Hare quota would give $4/k$-undominated sets of $k$ candidates in ordinal elections by \Cref{thm:undominated}.

\Cref{thm:main} gives a single committee in the additament core+ that is $6$-Lindahl1, whereas \Cref{thm:four} achieves $4$-Lindahl1 with a separately constructed committee. The gap comes from the budget that ordered harmonic entropy leaves for the second construction, which \Cref{lem:release} bounds in terms of the money each voter has spent.

\begin{open}\label{open:joint-four}
Does every election have a committee in the additament core+ that is also $4$-Lindahl1? Is there such a committee that is $\alpha$-Lindahl1 for some universal constant $\alpha<6$?
\end{open}

\begin{open}\label{open:compute}
Can a committee in the additament core+ at the Droop quota be computed in polynomial time, even for unit costs?
\end{open}
\Cref{thm:unary} answers this question at the Hare quota, and its committee is also in the additament core at the Droop quota. For a fixed election, running the algorithm at a quota slightly above the Droop quota also excludes fractional deviations, but the required shift can be exponentially small in the encoding length of the utilities (\Cref{app:polytime_algorithm}), so this gives no polynomial bound. An exact algorithm would in particular compute core+ committees at the Droop quota for approval ballots, which \citet{BGP2026} leave open. Polynomial-time computation of the $4$- and $6$-Lindahl1 committees also remains open, because those constructions use fixed points.

\bibliography{additament-core-pb}

\clearpage
\section*{\centering Appendix}
\appendix

\section{The Harmonic Entropy Rule}\label{app:entropy}

In this appendix and the next, we prove \Cref{thm:entropy}, which we restate.

\thmentropy*

\citet{Sko2026} extends the harmonic entropy rule of \citet{BGP2026} to additive utilities and arbitrary costs by subtracting the cost of a committee from its harmonic entropy and breaking ties in favor of maximum cost, and proves that the resulting rule satisfies the core up to one at the Hare quota. We use the same score and tie-breaking, with the payment systems of \Cref{subsec:payment_certificates} with reserve sizes one, so that each voter's reserve $r_i$ equals her money-per-utility ratio. This appendix proves the first part of \Cref{thm:entropy}, and \Cref{app:entropy-limit} proves the second. We first define harmonic entropy and outline the proof; the remaining subsections contain the proofs.

\subsection{Harmonic Entropy}\label{subsec:harmonic_entropy}

Harmonic entropy measures how balanced each voter's money-per-utility ratios are. It is based on the sequence of ratios that a voter would have if more and more candidates were added to the committee. Assume that in a payment system a voter currently pays $\vec p=(p(c))_{c\in W}$ for the selected candidates, has utilities $\vec u=(u(c))_{c\in W}$ for them, and has a reserve of $r$; we temporarily omit her index. Suppose that new candidates of total utility $t\ge0$ are added and that she pays for them at her new ratio, reducing her payments for the selected candidates as in \Cref{fig:ordinary-thinning}. Her reserve together with the payments for the new candidates then pays for $1+t$ units of utility, so her new reserve $r'$ is the ratio $\sigma^{\vec p}(1+t)$ from \Cref{def:clipping}, that is, the unique solution of
\begin{equation}\label{eq:updated_residual}
(1+t)r'+\sum_{c\in W}\min\set*{p(c),u(c)r'}=1.
\end{equation}
Since the left-hand side is at least one at $r'=r$, we have $0<r'\le r$.

\begin{definition}[Residual after adding candidates]\label{def:ordinary-thinning}
For $t\ge0$, let $r_t^{\vec u}(\vec p)$ be the unique solution $r'$ of \Cref{eq:updated_residual}, and let $\Thin_t^{\vec u}(\vec p)$ be the resulting payments: each $c\in W$ receives $\min\{p(c),u(c)r_t^{\vec u}(\vec p)\}$, each new candidate $c$ receives $u(c)r_t^{\vec u}(\vec p)$, and the new reserve is $r_t^{\vec u}(\vec p)$. If $\vec p$ or $\vec u$ are clear from the context, we omit them from the notation.
\end{definition}

In particular, $r_0=r$. We call the operation $\Thin_t$ \emph{thinning}.

The values of $r_t$ for $t\ge0$ measure how balanced the payments of a voter are. To see this, first consider a voter whose payments are as balanced as possible, meaning that all her money-per-utility ratios are the same and equal to her reserve. Her reserve is $\frac1{u(W)+1}$ and $r_t=\frac1{u(W)+1+t}$. In contrast, consider a voter whose payments are as unbalanced as possible, meaning that all her money is in her reserve. For this voter $r_t=\frac1{1+t}$, so the residuals are much larger. Based on this, we define harmonic entropy as a measure of balance by subtracting the voter's sequence $(r_\ell)_{\ell\in\N}$ from the most unbalanced sequence $(\frac1{\ell+1})_{\ell\in\N}$.\footnote{Using this most unbalanced sequence is a design choice that ensures\emdash it is not hard to check\emdash that harmonic entropy is nonnegative.}

\begin{definition}[Harmonic entropy]\label{def:entropy}
The \emph{harmonic entropy} of the payments of a voter is
$$
F_{\vec u}(\vec p)=\sum_{\ell=0}^{\infty}\left(\frac1{\ell+1}-r_\ell^{\vec u}(\vec p)\right).
$$
The harmonic entropy of a committee $W$ is the highest total harmonic entropy achievable by a payment system for $W$,
$$
\Ent(W)=\max\set*{\sum_{i\in N}F_{\vec u_i}(\vec p_i):(\vec p_i)_{i\in N}\in\Pay(W)}.
$$
\end{definition}

The series converges, and the maximum is attained; we verify both in \Cref{app:entropy-proofs}. Equipped with this definition, we can define the voting rule.

\begin{definition}[Harmonic entropy rule]\label{def:rule}
The \emph{harmonic entropy rule} selects a committee maximizing
$$
\Score(W)=\Ent(W)-q\cdot\cost(W)
$$
over all $W\subseteq C$, breaking ties in favor of maximum total cost.
\end{definition}

The rule maximizes over all committees, including infeasible ones; the cost term ensures feasibility, and the tie-break ensures that \labelcref{property:strong_funded_outsiders} holds strictly. The heart of the proof of the first part of \Cref{thm:entropy} is the following lemma, which we prove in the remainder of this appendix.

\begin{lemma}\label{prop:entropy-stable}
The committee $W$ selected by the harmonic entropy rule is feasible, and every entropy-maximizing payment system for $W$ is stable at the levels
\begin{equation}\label{eq:kappa-choice}
\kappa_i=\max\left\{1,\frac1{c_0u_i(W)+a_i(W)}\right\}\qquad(i\in N).
\end{equation}
\end{lemma}

Every denominator in \Cref{eq:kappa-choice} is positive, because each voter values some candidate at one, so that $u_i(W)\ge1$ or $a_i(W)=1$. The proof has two parts. First, we show that if the voters' offers at level one fund an unselected candidate, then we can add this candidate without lowering the score. Each voter thins her payments, so that each residual $r_\ell$ moves to $r_{\ell+u_i(c)}$. Because the residuals are convex in $\ell$, the total decrease of all residuals is at least $u_i(c)$ times the first residual $r_0=r_i$, which is her offer. Hence the increase in entropy pays for the candidate, and the tie-break rules out such a candidate. A finer estimate of the same decrease shows that a voter who already receives utility $u_i(W)\ge1$ gains at least $r_iu_i(c)/(c_0u_i(W)+u_i(c))$, which gives the larger levels in \Cref{eq:kappa-choice}. Second, we show that if a committee exceeds the budget, then removing a suitable candidate strictly increases the score. The voters spend their reserves on candidates that are not yet fully funded. Because the committee costs more than the voters' total money, some candidate remains underfunded, and removing it costs each voter at most her payment for it in entropy.

\begin{proof}[Proof of the first part of \Cref{thm:entropy}]
By \Cref{prop:entropy-stable}, the committee $W$ selected by the rule is feasible and has a payment system with reserve sizes one that is stable at the levels in \Cref{eq:kappa-choice}. By \Cref{lem:payment-certificate}, every deviation $(y,z)$ affordable at the Hare quota has a voter $i$ with $y_i>0$ and
$$
u_i^W(y,z)<\Bigl(u_i(W)+\frac1{\kappa_i}\Bigr)y_i=\bigl(u_i(W)+\min\{1,c_0u_i(W)+a_i(W)\}\bigr)y_i.
$$
Since the minimum is at most one, no such deviation blocks $W$ with allowances one, so $W$ is in the core up to one at the Hare quota. Since $u_i(W)+c_0u_i(W)+a_i(W)\le(1+c_0)(u_i(W)+a_i(W))$, no such deviation blocks $W$ with allowances $a_i(W)$ at factor $1+c_0$ either.
\end{proof}

\subsection{Properties of the Residuals}\label{app:entropy-proofs}

We now prove \Cref{prop:entropy-stable}. We first note some properties of the residuals that will prove useful and are not difficult to obtain from \Cref{def:ordinary-thinning}.

\begin{lemma}\label{prop:properties_or_residual}
For any voter's utilities $\vec u$ and payments $\vec p$ for a committee $W$, the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{prop:properties_or_residual:bounds} For every $t\ge0$,
\begin{equation}\label{eq:residual-bounds}
\frac1{1+u(W)+t}\le r_t\le\frac1{1+t}.
\end{equation}
\item\label{prop:properties_or_residual:convex} The function $t\mapsto r_t$ is continuous, strictly decreasing, and convex.
\item\label{prop:properties_or_residual:combination} Adding candidates with total utility $s$ and then candidates with total utility $t$ gives the same payments as adding them together. In particular, writing $(\vec u,s)$ for the utility vector with one additional entry of value $s$,
\begin{equation}\label{eq:residual-shift}
r_t^{(\vec u,s)}\bigl(\Thin_s^{\vec u}(\vec p)\bigr)=r_{s+t}^{\vec u}(\vec p)\qquad(s,t\ge0).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In \Cref{eq:updated_residual}, the clipped payments sum to between zero and $u(W)r_t$, which proves the bounds. The left-hand side of \Cref{eq:updated_residual} is continuous and strictly increasing in the proposed reserve, so its solution varies continuously with $t$. Increasing $t$ strictly increases the left-hand side at the old positive solution, so the new solution is smaller.

On an interval where $D=\{c\in W:p(c)>u(c)r_t\}$ is fixed, differentiating \Cref{eq:updated_residual} gives
\begin{equation}\label{eq:residual-derivative}
r_t'=-\frac{r_t}{1+t+u(D)},\qquad r_t''=\frac{2r_t}{(1+t+u(D))^2}.
\end{equation}
As $t$ increases, candidates can only enter $D$, and at each such change $r_t'$ jumps upward. This proves convexity.

Finally, at any reserve $z\le r_s$, clipping an old payment after the first addition gives exactly $\min\{p(c),u(c)z\}$, and the candidates added first contribute $sz$. Taking $z=r_{s+t}\le r_s$ therefore solves the equation for the second addition and gives all the claimed payments.
\end{proof}

The series in \Cref{def:entropy} converges uniformly over the payments, since by \Cref{eq:residual-bounds} its $\ell$th term lies between zero and $u(W)/(\ell+1)^2$. For fixed $t$, the solution of \Cref{eq:updated_residual} is continuous and convex in the payments. Indeed, the left-hand side is jointly concave in the payments and the proposed reserve. At a convex combination of two solutions it is therefore at least one, so the reserve solving the combined equation is at most the same convex combination of reserves. Thus $F_{\vec u}$ is continuous and concave in the payments. The set $\Pay(W)$ is nonempty, since every voter may keep all of her money in reserve, and it is compact, so the maximum in \Cref{def:entropy} is attained.

\subsection{Adding a Candidate}

We first show that if the voters together offer at least the cost of an unselected candidate, then the additional entropy pays for that cost.

\begin{definition}[Entropy gain]\label{def:gain}
For a voter $i$ with utilities $\vec u_i$ and payments $\vec p_i$, the \emph{entropy gain} from adding a candidate of utility $v\in[0,1]$ is
\begin{equation}\label{eq:insertion}
\Delta_i(v)=\sum_{\ell\ge0}\bigl(r_\ell^{\vec u_i}(\vec p_i)-r_{\ell+v}^{\vec u_i}(\vec p_i)\bigr).
\end{equation}
\end{definition}

By \Cref{eq:residual-shift}, $\Delta_i(v)$ is the increase in $F_{\vec u_i}$ when the voter thins her payments using $\Thin_v$. Convexity of the residuals gives $r_{\ell+v}\le(1-v)r_\ell+vr_{\ell+1}$. Summing over $\ell$ and using $r_0=r_i$ gives
\begin{equation}\label{eq:ent-add}
\Delta_i(v)\ge v\sum_{\ell\ge0}(r_\ell-r_{\ell+1})=vr_i.
\end{equation}

\begin{lemma}[Addition]\label{lem:addition}
For entropy-maximizing payments for $W$ and a candidate $c\notin W$,
\begin{equation}\label{eq:gain-addition}
\sum_{i\in N}\Delta_i(u_i(c))\ge q\cdot\cost(c)
\quad\Longrightarrow\quad \Score(W+c)\ge\Score(W).
\end{equation}
In particular, the implication holds if $\sum_ir_iu_i(c)\ge q\cdot\cost(c)$.
\end{lemma}
\begin{proof}
Put $v_i=u_i(c)$ and apply $\Thin_{v_i}$ to voter $i$'s payments. The total entropy increases by $G=\sum_i\Delta_i(v_i)$. Every old payment weakly decreases, and $c$ receives $P_c=\sum_iv_ir_{v_i}^{\vec u_i}(\vec p_i)\le\sum_iv_ir_i\le G$. If $P_c\le q\cdot\cost(c)$, the new payments form a payment system for $W+c$, which proves the claim.

If $P_c>q\cdot\cost(c)$, give the new payments weight $q\cdot\cost(c)/P_c$ and the old payments, extended by zero on $c$, the remaining weight. All conditions of a payment system are linear, both payment vectors satisfy them apart from the cap on $c$, and the mixed payments fund $c$ exactly. Old payments extended by zero on $c$ have the same harmonic entropy as before. By concavity of the entropy in the payments, the increase is at least $q\cdot\cost(c)G/P_c\ge q\cdot\cost(c)$, as required.
\end{proof}

\subsection{Removing a Candidate}

To prove the deletion lemma, another lemma is useful. It identifies the payments of the voters for candidates that are not fully funded: entropy would rise if any such candidate could receive more money from a voter who currently pays a higher ratio elsewhere.

\begin{lemma}\label{lem:balance}
In any entropy-maximizing payment system for $W$, every candidate $c\in W$ with $\sum_{i\in N}p_i(c)<q\cdot\cost(c)$ satisfies $p_i(c)=r_iu_i(c)$ for every voter $i\in N$.
\end{lemma}
\begin{proof}
Assume towards a contradiction that some voter $i$ has $p_i(c)<r_iu_i(c)$; in particular $u_i(c)>0$. Let $D$ be the set of candidates $d$ with $u_i(d)>0$ and $p_i(d)=r_iu_i(d)$. Reduce her reserve by $\varepsilon>0$, reduce her payment for each $d\in D$ by $\varepsilon u_i(d)$, and increase her payment for $c$ by $\varepsilon(1+u_i(D))$. For sufficiently small $\varepsilon$, these payments satisfy all caps and the conditions of \Cref{def:payment-system}. We show that this operation increases the harmonic entropy of voter $i$, while leaving all other payments unchanged, a contradiction. The residual $r_0$ decreases by $\varepsilon$. Choose $\varepsilon<r_i-r_1$, where $r_1$ is her former residual after adding utility one. At any former solution $r_\ell$ with integer $\ell\ge1$, every reduced payment is still at least $u_i(d)r_\ell$, and increasing the payment for $c$ can only increase the left-hand side of \Cref{eq:updated_residual}. Hence no other $r_\ell$ increases, so her harmonic entropy strictly increases.
\end{proof}

Suppose the committee costs more than the public budget. Even if the voters distribute all of their remaining money, some candidate will still be underfunded. We arrange this distribution so that removing one such candidate costs each voter at most her payment for it in entropy.

\begin{lemma}[Deletion]\label{lem:deletion}
If $q\cdot\cost(W)>n$, there is a candidate $d\in W$ such that
\begin{equation}\label{eq:deletion-gap}
\Score(W-d)-\Score(W)\ge\frac{q\cdot\cost(W)-n}{|W|}>0.
\end{equation}
\end{lemma}
\begin{proof}
Take entropy-maximizing payments for $W$. Write $P_c=\sum_ip_i(c)$ and let $U=\{c\in W:P_c<q\cdot\cost(c)\}$ be the set of underfunded candidates. Let us assume that each voter distributes her entire reserve among the candidates in $U$, with voter $i$ spending $w_i(c)\ge0$ of her reserve on candidate $c\in U$, so that $\sum_{c\in U}w_i(c)=r_i$, and that no candidate becomes overfunded, so that $P_c+\sum_iw_i(c)\le q\cdot\cost(c)$. Such amounts exist, although they may require a voter to pay for a candidate she values at zero, because the total capacity left on $U$ exceeds the voters' reserves:
\[
\sum_{c\in U}\bigl(q\cdot\cost(c)-P_c\bigr)=q\cdot\cost(W)-n+\sum_ir_i>\sum_ir_i.
\]
Among all such amounts, we select one that minimizes the total amount paid by voters for candidates they value at zero, and among these, one that minimizes
\[
\sum_{\substack{i\in N,\ c\in U\\u_i(c)>0}}\frac{(p_i(c)+w_i(c))^2}{u_i(c)}.
\]
Both minima are attained by compactness. Write $\widehat p_i(c)=p_i(c)+w_i(c)$ for $c\in U$ and $\widehat p_i(c)=p_i(c)$ for $c\in W\setminus U$.

Choose a candidate $d$ with maximum remaining deficit $q\cdot\cost(d)-\sum_i\widehat p_i(d)$. This deficit is at least $(q\cdot\cost(W)-n)/|W|$, since the amounts $\widehat p$ total $n$. Fix any voter $i$ with $s=u_i(d)>0$. First, she pays nothing for candidates she values at zero: moving such a payment to $d$ would reduce the first objective. Second, $d$ attains her highest payment per unit of utility. Indeed, on $U$ her original payments were $r_iu_i(c)$ by \Cref{lem:balance}, whereas outside $U$ her ratios are at most $r_i$. If some candidate $c$ had a higher ratio than $d$, then $w_i(c)>0$, and moving a small amount of her payment from $c$ to $d$ would lower the quadratic objective, whose marginal value is twice the payment per unit of utility.

We use the amounts $\widehat p_i$ in two ways: the first recovers her original payments, and the second gives her payments after $d$ is deleted. For $t>0$, let $\widehat r_t$ be the unique solution of
\[
t\widehat r_t+\sum_{c\in W}\min\{\widehat p_i(c),u_i(c)\widehat r_t\}=1,
\]
and put $\widehat r_0=\widehat p_i(d)/s$, her highest payment per unit of utility. Since her amounts sum to one on positive-utility candidates, this is the limit of $\widehat r_t$ as $t\downarrow0$. The same differentiation as in \Cref{eq:residual-derivative}, with $t$ in place of $1+t$, shows that $\widehat r_t$ is decreasing and convex.

Clipping the amounts at ratio $r_i$ gives back every original payment: on $U$ this follows from \Cref{lem:balance}, and on $W\setminus U$ every original payment was already at most $r_iu_i(c)$. The budget identity therefore gives $\widehat r_1=r_i$. For $W-d$, use the new payments
\begin{equation}\label{eq:deletion-reserve}
r_i^-=\widehat r_{1-s},\qquad p_i^-(c)=\min\{\widehat p_i(c),u_i(c)r_i^-\}\quad(c\in W-d).
\end{equation}
Since $d$ has the highest ratio, its clipped payment at $r_i^-$ is $sr_i^-$, and together with $(1-s)r_i^-$ this is exactly the new reserve $r_i^-$. Thus the new payments and reserve sum to one, including when $s=1$. They satisfy $p_i^-(c)\le u_i(c)r_i^-$, and the payments outside $U$ stay unchanged because $r_i^-\ge r_i$.

The original residual after adding utility $\ell$ was $\widehat r_{\ell+1}$, and the new residual is $\widehat r_{\ell+1-s}$, as follows by clipping \Cref{eq:deletion-reserve} once more and using the same identity for $d$. Convexity bounds the entropy loss by
\begin{align}
F_{\vec u_i}(\vec p_i)-F_{\vec u_i^-}(\vec p_i^-)
&=\sum_{\ell\ge0}\bigl(\widehat r_{\ell+1-s}-\widehat r_{\ell+1}\bigr)\notag\\
&\le s\sum_{\ell\ge0}\bigl(\widehat r_\ell-\widehat r_{\ell+1}\bigr)=s\widehat r_0=\widehat p_i(d),\label{eq:ent-delete}
\end{align}
where $\vec u_i^-$ is the utility vector on $W-d$. Every voter with $u_i(d)=0$ keeps her original reserve and payments, with zero entropy loss. All surviving payments are bounded by the amounts $\widehat p$, so every candidate meets its cap. The total loss is at most $\sum_i\widehat p_i(d)$, whereas deleting $d$ saves $q\cdot\cost(d)$. The deficit of $d$ gives \Cref{eq:deletion-gap}.
\end{proof}

\subsection{Stability at Larger Levels}

To obtain the levels in \Cref{eq:kappa-choice}, we strengthen the bound \Cref{eq:ent-add} on the entropy gain for voters who already receive utility at least one from the committee.

\begin{lemma}\label{lem:gain-bound}
For any voter's payments with $u_i(W)\ge1$ and $0<v\le1$,
\[
\Delta_i(v)\ge\frac{r_iv}{c_0u_i(W)+v}.
\]
\end{lemma}
\begin{proof}
Write $U=u_i(W)$, $D=1+U$, and $r_t=r_t^{\vec u_i}(\vec p_i)$. We compare the voter's residuals with the sequence $r_iD/(D+t)$. On an interval where the clipped candidates have fixed total utility $x\le U$, \Cref{eq:updated_residual} gives $r_t=y/(1+t+x)$ for a constant $y>0$. Thus $(D+t)r_t=y(1+(U-x)/(1+t+x))$ is nonincreasing and convex there. Its derivative jumps upward at a change in the clipped candidates by \Cref{eq:residual-derivative}, so $(D+t)r_t$ is nonincreasing and convex everywhere.

Monotonicity gives $r_\ell\le r_iD/(D+\ell)$. Applying convexity at $\ell+v$ and rearranging gives
\[
r_\ell-r_{\ell+v}\ge\beta_\ell(r_\ell-r_{\ell+1}),
\qquad \beta_\ell=\frac{v(D+\ell+1)}{D+\ell+v}.
\]
The sequence $\beta_\ell$ is nonincreasing. Summing by parts and using the upper bounds on the subtracted residuals, we obtain
\begin{align*}
\Delta_i(v)
&\ge \beta_0 r_i-\sum_{\ell\ge1}(\beta_{\ell-1}-\beta_\ell)r_\ell\\
&\ge r_iD\sum_{\ell\ge0}\beta_\ell\left(\frac1{D+\ell}-\frac1{D+\ell+1}\right)
=r_iDv\sum_{\ell\ge0}\frac1{(D+\ell)(D+\ell+v)}.
\end{align*}
To bound the last sum, note that $UD/(D+\ell)^2$ equals $(U/(U+1))(1+\ell/(U+1))^{-2}$ and hence increases with $U$. Taking $U=1$ gives
\[
UD\sum_{\ell\ge0}\frac1{(D+\ell)^2}\ge 2\sum_{\ell\ge0}\frac1{(2+\ell)^2}=\frac1{c_0}.
\]
Finally, $(D+\ell+v)/(D+\ell)\le(D+v)/D$ and $c_0U\le D$. Substitution gives
\[
\Delta_i(v)\ge\frac{r_ivD^2}{D+v}\sum_{\ell\ge0}\frac1{(D+\ell)^2}
\ge\frac{r_ivD}{c_0U(D+v)}
\ge\frac{r_iv}{c_0U+v}.
\]
\end{proof}

\begin{proof}[Proof of \Cref{prop:entropy-stable}]
Let $W$ be the selected committee and take entropy-maximizing payments for it. If $W$ were infeasible, \Cref{lem:deletion} would strictly improve the score. Thus $W$ is feasible. By \Cref{eq:gain-addition} and the maximum-cost tie-break,
\begin{equation}\label{eq:outside-gain}
\sum_{i\in N}\Delta_i(u_i(c))<q\cdot\cost(c)\qquad(c\in C\setminus W).
\end{equation}
Fix a voter $i$, and put $U=u_i(W)$ and $a=a_i(W)$. If $c_0U+a\ge1$, then $\kappa_i=1$, and \Cref{eq:ent-add} gives $\Delta_i(u_i(c))\ge\kappa_ir_iu_i(c)$ for every unselected candidate $c$. Otherwise $a<1$, so a selected candidate gives $i$ utility one and $U\ge1$. For every unselected candidate of positive utility $v\le a$, \Cref{lem:gain-bound} gives
$$
\Delta_i(v)\ge\frac{r_iv}{c_0U+v}\ge\frac{r_iv}{c_0U+a}=\kappa_ir_iv,
$$
and the same inequality is trivial for $v=0$. Summing over the voters and applying \Cref{eq:outside-gain} proves stability at the levels $\kappa_i$.
\end{proof}

\section{The Limit of Harmonic Entropy}\label{app:entropy-limit}

In this appendix we prove the second part of \Cref{thm:entropy}: no factor smaller than $1+c_0$ holds for the harmonic entropy rule. This does not concern ordered harmonic entropy, whose committee is in the additament core+ at the Hare quota by \Cref{prop:exact-slack,prop:exact-feasible,lem:exact-certificate}.

\begin{lemma}\label{lem:entropy-tight}
For every $1\le\alpha<1+c_0$, there is an election with utilities in $\{0,1/n,1\}$ and costs in $\{1,n\}$ in which the harmonic entropy rule selects a unique committee $W$, and $W$ is not in the $\alpha$-additament core at the Hare quota.
\end{lemma}

Before the proof, we describe the election and explain what goes wrong. One expensive candidate gives every voter utility one. There are also $n$ cheap candidates, and each of them gives utility $1/n$ to roughly $c_0n$ voters. The rule selects only the expensive candidate, and every voter pays half of her money for it and keeps the other half in reserve. Her reserve is meant for one more unit of utility, but every candidate she can still obtain gives her only $1/n$. At her money-per-utility ratio of $1/2$, she offers only $1/(2n)$ for each cheap candidate she values, so no cheap candidate attracts enough offers to be added. Nevertheless, the grand coalition can afford all candidates, and this proposal gives every voter almost $1+c_0$ times her utility for the committee together with any single additional candidate. More generally, harmonic entropy rewards an addition through the decrease of the residuals $r_\ell$, which correspond to hypothetical further units of utility. When the voter already receives utility $u_i(W)\ge1$ from the committee, this decrease is spread over many such units, and we can only guarantee her a gain of $r_iu_i(c)/(c_0u_i(W)+u_i(c))$ (\Cref{lem:gain-bound}); the election shows that the resulting factor cannot be improved.

Let $H(x)=\sum_{j\ge1}(1/j-1/(j+x))$ for $x\ge0$, the usual continuous extension of the harmonic numbers. Its series and its first two derivatives converge locally uniformly, so $H$ is increasing and strictly concave, with $H(0)=0$, $H(1)=1$, and $H'(1)=\sum_{j\ge1}(j+1)^{-2}=\pi^2/6-1$. In particular, $c_0=1/(2H'(1))$. By \Cref{eq:residual-bounds}, a voter who receives utility $x$ from a committee has harmonic entropy at most $\sum_{\ell\ge0}(1/(\ell+1)-1/(\ell+1+x))=H(x)$ in every payment system.

\begin{proof}[Proof of \Cref{lem:entropy-tight}]
Take $n\ge2$ voters, budget $b=2n$, and $k=\lfloor c_0n\rfloor$, so that $q=1/2$. There is one candidate $a$ of cost $n$ that gives every voter utility one. There are also $n$ candidates $d_0,\ldots,d_{n-1}$ of cost one. Voter $i$ values $d_i,d_{i+1},\ldots,d_{i+k-1}$ at $1/n$ and all other cheap candidates at zero, with indices modulo $n$. Thus every voter values exactly $k$ cheap candidates, and each cheap candidate has exactly $k$ supporters. The candidate $a$ costs $n/2$ in voter money, and each cheap candidate costs $1/2$.

We first show that $W=\{a\}$ uniquely maximizes the score. The payments $p_i(a)=r_i=1/2$ form a payment system and give every voter harmonic entropy $H(1)=1$, the largest possible value for utility one. This proves $\Ent(W)=n$ and $\Score(W)=n/2$. Now consider any other committee $Z$, let $s$ be its number of cheap candidates, and let $x_i=u_i(Z)$. The sum of the voters' utilities is $\sum_ix_i=n\one_{\{a\in Z\}}+ks/n$. Applying the tangent bound $H(x)\le1+H'(1)(x-1)$ to every voter gives
\begin{align*}
\Score(Z)&\le\sum_i\bigl(1+H'(1)(x_i-1)\bigr)-\frac{n\one_{\{a\in Z\}}+s}{2}\\
&=n\bigl(1-H'(1)\bigr)+n\left(H'(1)-\frac12\right)\one_{\{a\in Z\}}+\left(\frac{H'(1)k}{n}-\frac12\right)s.
\end{align*}
The coefficient of $s$ is nonpositive because $k/n\le c_0=1/(2H'(1))$. If $a\notin Z$, the bound is $n(1-H'(1))<n/2$, since $H'(1)>1/2$. If $a\in Z$ and $s>0$, the bound is at most $n/2$, and the tangent bound is strict for every voter who values a selected cheap candidate; such a voter exists because $k\ge1$ for $n\ge2$. Hence every $Z\ne\{a\}$ has a smaller score, independently of tie-breaking.

Finally, the grand coalition can afford $T=C$ at the Hare quota, because $\cost(C)=2n=b$. Every voter receives utility $1+k/n$ from $T$ and utility one from $W=\{a\}$, and her favorite unselected candidate has utility $1/n$. Thus every voter strictly prefers $T$ to $W$, and
$$
\frac{u_i(T)}{u_i(W)+a_i(W)}=\frac{n+\lfloor c_0n\rfloor}{n+1},
$$
which tends to $1+c_0$ as $n\to\infty$. For $n$ large enough that this ratio is at least $\alpha$, the deviation $(N,C)$ blocks $W$ with allowances $a_i(W)$ at factor $\alpha$.
\end{proof}

This proves the second part of \Cref{thm:entropy}. In this election, the whole candidate set is feasible, so adding the remaining candidates to the committee eliminates the objection. The example therefore concerns the committee selected by the rule, not the guarantees that can be obtained by extending it.

\section{Additions During a Removal}\label{app:exact-moving}

We prove \Cref{lem:exact-removal-addition}. Fix a voter, omit her index, and use the notation of \Cref{subsec:exact-removal}: before $c$ is added, $\psi$ is her ratio function from \Cref{eq:exact-removal-rate}, $v_1\ge v_2\ge\cdots$ are the entries of her list other than the removed part of $d$, with prefix sums $s_j$ and $s_0=0$, and $\Phi(\zeta)$ is given by \Cref{eq:exact-moving-score}.

\begin{proof}[Proof of \Cref{lem:exact-removal-addition}]
Write $v=u(c)$ and $t_c=\max\{v_1,\zeta_0\}-\zeta_0$, so that her amount for $c$ is $v\psi(t_c)$. If $v=0$, adding $c$ changes neither her list nor $\psi$, so $\widetilde\Phi=\Phi$, and all claims hold. Assume $v>0$, and recall that $\widetilde\psi$ is the solution of \Cref{eq:exact-removal-rate} with $X+c$ in place of $X$. For every $t$ in the domain of $\psi$,
\begin{equation}\label{eq:exact-moving-shift}
\widetilde\psi(t)\le\psi(t),\qquad\text{and}\qquad\widetilde\psi(t)=\psi(t+v)\quad\text{if }t+v\ge t_c.
\end{equation}
The inequality holds because $c$ adds a nonnegative term to the left-hand side of \Cref{eq:exact-removal-rate}. For the equality, note that $\psi(t+v)\le\psi(t_c)$, so the term of $c$ at ratio $\psi(t+v)$ is $\min\{v\psi(t_c),v\psi(t+v)\}=v\psi(t+v)$. Substituting $\psi(t+v)$ into the equation for $X+c$ therefore gives \Cref{eq:exact-removal-rate} for $X$ at $t+v$.

At $\zeta=\zeta_0$, the first entry of the voter's list is $\max\{v_1,\zeta_0\}=t_c+\zeta_0$, and her ratio at reserve size $s$ is $g(s)=\psi(s-\zeta_0)$, which is decreasing and convex on $[t_c+\zeta_0,\infty)$. Adding $c$ removes the entry $v$ from her list. The first entry of the new list is either the old first entry or, if $v$ was the old first entry, the old second entry, which together with $v$ is at least the old first entry. Hence every prefix sum $s$ of the new list satisfies $s+v\ge t_c+\zeta_0$, and by \Cref{eq:exact-moving-shift} her new ratio at $s$ is $\widetilde\psi(s-\zeta_0)=\psi(s+v-\zeta_0)=g(s+v)$. \Cref{lem:exact-add} therefore gives $\widetilde\Phi(\zeta_0)-\Phi(\zeta_0)\ge vg(t_c+\zeta_0)=v\psi(t_c)$, which is her amount for $c$. Her new money-per-utility ratio is $g(s'+v)\le g(t_c+\zeta_0)$, where $s'$ is the first prefix sum of the new list, so her offers weakly decrease. If $u(d)=0$, then $\zeta_0=u(d)$, and the proof is complete.

It remains to compare the decrease of the two scores for $u(d)>0$ as $\zeta$ grows from $\zeta_0$ to $u(d)$. There are finitely many values of $\zeta$ at which the position of the entry $\zeta$ in the list changes or one of the arguments of $\psi$ or $\widetilde\psi$ in \Cref{eq:exact-moving-score} reaches a point at which the set of candidates paying their full amount changes. Away from these values, \Cref{eq:exact-moving-score} is differentiable in $\zeta$, with
\begin{equation}\label{eq:exact-removal-slope}
-\Phi'(\zeta)=\psi(s_\ell)+\sum_{j\le\ell}v_j\bigl(-\psi'(s_j-\zeta)\bigr),
\qquad \ell=|\{j:v_j\ge \zeta\}|,
\end{equation}
and the same formula holds for $\widetilde\Phi$ with $\widetilde\psi$ and the list without the entry $v$.

We compare the two expressions term by term. First, $-\widetilde\psi'(t)\le-\psi'(t)$ wherever both derivatives exist. Indeed, on an interval on which the set $Y$ of candidates $c'\in X$ with $u(c')\psi(t)<\widehat p(c')$ is fixed, differentiating \Cref{eq:exact-removal-rate} gives
\[
-\psi'(t)=\frac{\psi(t)}{t+u(d)+\sum_{c'\in Y}u(c')}.
\]
The analogous formula for $\widetilde\psi$ has the numerator $\widetilde\psi(t)\le\psi(t)$, and its sum ranges over a superset of $Y$, possibly including $c$, because a lower ratio leaves more candidates below their amounts.

Now fix $\zeta\in(\zeta_0,u(d))$ away from the finitely many exceptional values. If $v<\zeta$, then all entries $v_j\ge \zeta$ precede $v$, so removing $v$ leaves the prefix sums $s_j$ with $j\le\ell$ unchanged. Comparing \Cref{eq:exact-removal-slope} term by term, using $\widetilde\psi\le\psi$ and $-\widetilde\psi'\le-\psi'$, gives $-\widetilde\Phi'(\zeta)\le-\Phi'(\zeta)$. If $v\ge \zeta$, the summand for $v$ disappears from \Cref{eq:exact-removal-slope}. The entries preceding $v$ keep their prefix sums, and their summands weakly decrease as before. An entry $v_j$ after $v$ with $j\le\ell$ has the new prefix sum $s_j-v$. Since $v_j\ge \zeta$ and $j\ge2$, we have $s_j-\zeta\ge s_{j-1}\ge v_1\ge t_c$, so \Cref{eq:exact-moving-shift} at $t=s_j-v-\zeta$ gives $\widetilde\psi'(s_j-v-\zeta)=\psi'(s_j-\zeta)$, and this summand is unchanged. The first term is also unchanged: in the new list, the entry $\zeta$ has prefix sum $s_\ell-v+\zeta$, and $\widetilde\psi(s_\ell-v)=\psi(s_\ell)$ by \Cref{eq:exact-moving-shift}, using $s_\ell\ge v_1\ge t_c$. Hence $-\widetilde\Phi'(\zeta)\le-\Phi'(\zeta)$ in both cases.

Both scores are continuous in $\zeta$, including where the entry $\zeta$ passes an entry of equal utility, because two entries of equal utility contribute the same amount in either order. Between the exceptional values, both scores are continuously differentiable. Integrating from $\zeta_0$ to $u(d)$ gives $\widetilde\Phi(u(d))-\widetilde\Phi(\zeta_0)\ge\Phi(u(d))-\Phi(\zeta_0)$, which is the first inequality.
\end{proof}

\section{Computing the Additament Core}\label{app:polytime_algorithm}

We now prove \Cref{thm:unary}, which we restate.

\thmunary*

The algorithm is a local search guided by the ordered score of \Cref{sec:exact-candidate}. Instead of maximizing the score, it maintains an eligible pair and improves it by the two moves in the proofs of \Cref{prop:exact-slack,prop:exact-feasible}. The removal of a candidate in the latter proof starts from the amounts of \Cref{lem:exact-extend}, which rely on the maximality of the pair. We obtain such amounts instead by explicit transfers of money, and we carry out the removal on a uniform grid.

Throughout this appendix, the costs and the budget $B$ are positive integers, the utilities are rational, the phantom utility is half the smallest positive utility, and $q_c=q\cdot\cost(c)$ with $q=n/B$. Recall that a pair $(W,\vec p)$ is eligible if $\vec p$ is a weakly stable payment system for $W$ with reserve sizes $\bar a_i(W)$; here $W$ need not be feasible. We use two bounds. First, every voter offers at most one for every unselected candidate $c$, because $u_i(c)\le\bar a_i(W)$ and $\sigma_i=r_i/\bar a_i(W)\le1/\bar a_i(W)$; hence the offers for a candidate total at most $n$. Second, every term $v_j\sigma_i(s_j)$ of an ordered harmonic entropy lies in $[0,1]$, because $v_j\le s_j$ and $s_j\sigma_i(s_j)\le1$ by \Cref{eq:exact-rate}, and each list has at most $m+1$ entries. Let $\delta=n/(Bm)$. If $W$ is infeasible, then $\cost(W)\ge B+1$ by integrality, so
\begin{equation}\label{eq:alg-margin}
\sum_{c\in W}q_c-n=\frac nB\bigl(\cost(W)-B\bigr)\ge\frac nB\ge|W|\,\delta.
\end{equation}

\paragraph{The local search.} Start with the committee $W$ of all candidates with $q_c\le n$, that is, of cost at most $B$, with all payments zero and all reserves one. This pair is eligible, because every unselected candidate has $q_c>n$. Then repeat the following steps.
\begin{enumerate}[label=(\roman*)]
\item If the offers for some unselected candidate total exactly its cost, add it as in the proof of \Cref{prop:exact-slack}. This gives an eligible pair whose ordered score is at least as large.
\item Otherwise, if $W$ is feasible, stop.
\item Otherwise, apply the deletion step below. It gives an eligible pair for a committee $(W-d)\cup D$ whose ordered score is larger by at least $3\delta/8$.
\end{enumerate}
When the search stops, the committee is feasible and its payment system is stable, so \Cref{lem:exact-certificate} shows that the committee is in the additament core+ at the Hare quota. Every selected candidate has $q_c\le n$: this holds initially, and both moves add only candidates whose offers, which total at most $n$, reach or exceed their costs at some point. Hence the ordered score lies between $-n(m+1)-nm$ and $0$. The ordered score plus $(\delta/8)|W|$ increases by at least $\delta/8$ in step (i), and by at least $3\delta/8-\delta/8$ in step (iii), because a deletion step removes one candidate. This quantity ranges over an interval of length at most $n(2m+1)+\delta m/8$, so the search stops after at most $8n(2m+1)/\delta+m=O(Bm^2)$ steps.

\paragraph{Preparing a deletion.} Let $(W,\vec p)$ be an eligible pair with $W$ infeasible. We maintain amounts $\widehat p_i(c)\ge0$ for $i\in N$ and $c\in W$ and unspent amounts $\widehat r_i\ge0$, initially $\widehat p_i(c)=p_i(c)$ and $\widehat r_i=r_i$, such that each voter's amounts and unspent amount total one, the amounts for each $c\in W$ total at most $q_c$, and $\widehat p_i(c)=0$ whenever $u_i(c)=0$. For $\sigma\ge0$, let $E_i(\sigma)=1-\sum_{c\in W}\min\{\widehat p_i(c),u_i(c)\sigma\}$. By \Cref{eq:exact-rate}, the ratio $\sigma_i(t)$ obtained by clipping the amounts at reserve size $t$ is the unique solution of $t\sigma=E_i(\sigma)$. Hence, if $E_i$ decreases pointwise, then every ratio $\sigma_i(t)$ weakly decreases, so the ordered score weakly increases and every offer weakly decreases.

A \emph{pass} chooses $d\in W$ whose deficit $q_d-\sum_i\widehat p_i(d)$ is maximum. The amounts total at most $n$, so by \Cref{eq:alg-margin} this deficit is at least $\delta$. For each voter $i$ with $u_i(d)>0$, let $h_i>0$ be the unique solution of
\begin{equation}\label{eq:alg-target}
u_i(d)h_i+\sum_{c\in W-d}\min\{\widehat p_i(c),u_i(c)h_i\}=1,
\end{equation}
and let $y_i=u_i(d)h_i$. For such a voter, the left-hand side of \Cref{eq:alg-target} is increasing in $h_i$ and at most one at $h_i=\widehat p_i(d)/u_i(d)$, so $y_i\ge\widehat p_i(d)$, and
$$
y_i-\widehat p_i(d)=\widehat r_i+\sum_{c\in W-d}\bigl(\widehat p_i(c)-u_i(c)h_i\bigr)_+.
$$
She can thus raise her amount for $d$ to $y_i$ by moving her unspent amount and, for each $c\in W-d$, the part of $\widehat p_i(c)$ above $u_i(c)h_i$; we call these her \emph{sources}. A voter with $u_i(d)=0$ has $\widehat p_i(d)=0$; we put $y_i=0$, and she keeps her amounts and her unspent amount throughout the pass. If $\sum_iy_i\le q_d-\delta/2$, every voter makes this entire transfer, and the preparation ends. Otherwise, the voters transfer in a fixed order, each from her sources in a fixed order, until either every voter has transferred $y_i-\widehat p_i(d)$ or the amounts for $d$ total $q_d$, and the next pass starts. In such a pass the amounts for $d$ increase by at least $\delta/2$, since they start at most at $q_d-\delta$ and end either at $q_d$ or at $\sum_iy_i>q_d-\delta/2$. Every pass maintains the three properties of the amounts.

Every transfer by voter $i$ weakly decreases $E_i$ pointwise. Indeed, let $\widehat p'_i(d)\le y_i$ be her new amount for $d$. Every source $c\in W-d$ keeps an amount of at least $u_i(c)h_i$. For $\sigma\le\widehat p'_i(d)/u_i(d)$, which is at most $h_i$, the terms of the sources in $E_i(\sigma)$ therefore do not change, and the term of $d$ weakly increases. For larger $\sigma$, the term of $d$ increases by the entire transfer, which is at least the total decrease of the terms of the sources.

To bound the number of passes, let $M=\lceil4n/\delta\rceil$ and
$$
\Gamma=\sum_{i\in N}\ \sum_{c\in W:\,u_i(c)>0}\ \sum_{\ell=1}^ME_i\Bigl(\frac{\ell}{Mu_i(c)}\Bigr),
$$
which lies in $[0,nmM]$ because $0\le\widehat r_i\le E_i\le1$. Suppose that voter $i$ raises her amount for $d$ from $x$ to $x+e_i$ in a pass, and put $\ell=\lfloor M(x+e_i)\rfloor$. If $\ell\ge1$, then at $\sigma=\ell/(Mu_i(d))\le(x+e_i)/u_i(d)$ the term of $d$ in $E_i(\sigma)$ increases from at most $x$ to $\ell/M\ge x+e_i-1/M$, while the terms of the sources do not change, so the corresponding summand of $\Gamma$ decreases by at least $e_i-1/M$. If $\ell=0$, then $e_i<1/M$. All other summands weakly decrease. Hence a pass that does not end the preparation decreases $\Gamma$ by at least $\delta/2-n/M\ge\delta/4$, and there are at most $4nmM/\delta$ such passes.

After the last pass, the amounts for $d$ total at most $q_d-\delta/2$, and every voter $i$ with $u_i(d)>0$ has $\widehat r_i=0$ and $\widehat p_i(c)\le u_i(c)h_i$ for $c\in W-d$. Her amounts therefore total one, and $\widehat p_i(d)/u_i(d)=h_i\ge\widehat p_i(c)/u_i(c)$ for every $c\in W$ with $u_i(c)>0$. Clipping each voter's amounts at reserve size $\bar a_i(W)$ gives a payment system for $W$ by \Cref{prop:clipping}. Since every $E_i$ only decreased, this payment system is weakly stable, and its ordered score is at least that of $\vec p$. Together with this payment system, the amounts satisfy the three conclusions of \Cref{lem:exact-extend}, and $q_d-\sum_i\widehat p_i(d)\ge\delta/2$.

\paragraph{Removal on a grid.} We now remove $d$ as in the proof of \Cref{prop:exact-feasible}, but we check for additions only at the times $\theta_j=j/J$ for $j=0,\ldots,J$, where $J=\lceil8nm/\delta\rceil$. Between additions, the offers for an unselected candidate $c\ne d$ are nondecreasing and $n$-Lipschitz in $\theta$. Indeed, fix a voter, let $s=u_i(d)$ and $v=u_i(c)$, and let $v_1\ge v$ be the first entry of her list other than the removed part of $d$. By \Cref{subsec:exact-removal}, her offer is $v\psi(t)$ with $t=(v_1-\theta s)_+$. This is constant if $s=0$ or $t=0$. Otherwise, $t$ decreases in $\theta$ and $\psi$ is decreasing, and wherever $\psi$ is differentiable, differentiating \Cref{eq:exact-removal-rate} as in \Cref{app:exact-moving} gives $-\psi'(t)\le\psi(t)/(t+s)\le1/(t+s)^2$. Since $t+s\ge v_1\ge v$ and $t+s\ge s$, the derivative of her offer with respect to $\theta$ lies in $[0,vs/(t+s)^2]\subseteq[0,1]$, and the bound extends across the finitely many breakpoints because $\psi$ is continuous.

At each time $\theta_j$ with $j<J$, while some unselected candidate $c\ne d$ would receive offers totaling more than $q_c$ at time $\theta_{j+1}$ with the current committee, we add one such candidate at time $\theta_j$, with amounts equal to the current offers, as in the proof of \Cref{prop:exact-feasible}. By the Lipschitz bound, these amounts total at least $q_c-n/J$, and by \Cref{lem:exact-removal-addition}, the addition weakly decreases all other offers. By monotonicity, the offers for every unselected candidate other than $d$ then remain at most its cost until time $\theta_{j+1}$. There are at most $m$ additions.

The rest of the proof of \Cref{prop:exact-feasible} applies verbatim, since it uses the maximality of the selected pair only through \Cref{lem:exact-extend} and in its final sentence. It gives an eligible pair for $(W-d)\cup D$, where $D$ is the set of added candidates. Since the amounts for each added candidate fall short of its cost by at most $n/J$, the ordered score of this pair exceeds that of the prepared pair by at least $q_d-\sum_i\widehat p_i(d)-|D|n/J\ge\delta/2-\delta/8=3\delta/8$. Together with the preparation, this proves the claim in step (iii).

\paragraph{Arithmetic.} The algorithm uses only additions, subtractions, multiplications, divisions, and comparisons of rational numbers. Solving \Cref{eq:alg-target,eq:exact-rate}, or \Cref{eq:exact-removal-rate} at a grid time, amounts to sorting the ratios $\widehat p_i(c)/u_i(c)$ over the candidates $c$ with $u_i(c)>0$ and solving one linear equation. Its solution has the form $(1-\sum_{c\in S}\widehat p_i(c))/(t+\sum_{c\in S'}u_i(c))$ for disjoint sets $S$ and $S'$, where $t$ is a reserve size, $u_i(d)$, or $u_i(d)$ plus a reserve size adjusted at a grid time. The divisor therefore depends only on the utilities, the phantom utility, and the grid time, and it has polynomial bit length. Let $D$ be a common denominator of the stored amounts. Every new amount, offer, and ratio, including ratios greater than one, is obtained from stored amounts by an affine map whose coefficients have polynomial bit length, so each update multiplies $D$ by a factor of polynomial bit length. Since the stored amounts lie in $[0,1]$, every number has bit length polynomial in the input length and the number of operations.

The search makes $O(Bm^2)$ steps. A deletion step makes at most $1+4nmM/\delta$ passes and visits $J+1$ grid times, and each pass and each grid time uses a number of operations polynomial in $n$ and $m$. Since $M$ and $J$ are $O(Bm)$ and $O(Bm^2)$, the number of operations is polynomial in $n$, $m$, and $B$. For unit costs and an integral budget, we may assume $B<m$, since otherwise $C$ itself is feasible and in the additament core+; the number of operations is then polynomial in $n$ and $m$, and the algorithm is strongly polynomial.

\paragraph{The Droop quota.} A small change of the caps makes the returned committee also exclude every coalition proposing a committee that it can afford at the Droop quota. Suppose that $\cost(C)>b$, since otherwise $C$ itself is in the additament core+ at both quotas. A subset-sum dynamic program over the costs computes $b^+$ with $O(mb)$ operations. Run the algorithm with $q_c=q'\cost(c)$ for $q'=n/b^++1/(bb^+)$, and with $\delta=1/(bm)$. A committee has total cap at most $n$ exactly when it is feasible, because $q'b=(nb+1)/b^+\le n$ and $q'b^+=n+1/b$; the latter also gives the bound $\sum_{c\in W}q_c-n\ge|W|\delta$ of \Cref{eq:alg-margin} for every infeasible committee $W$. The analysis above applies verbatim, with numbers of steps, passes, and grid times polynomial in $n$, $m$, and $b$, and hence polynomial in $n$ and $m$ for unit costs. \Cref{lem:payment-certificate,lem:exact-certificate}, with $q'$ in place of $q$, show that no deviation with $\sum_iy_i\ge q'\cost(z)$ blocks the returned committee $W$ with allowances $a_i(W)$. This includes every deviation affordable at the Hare quota, because $q'\le n/b$. It also includes every deviation $(S,T)$ affordable at the Droop quota. Indeed, $t=\cost(T)$ is an integer with $nt<b^+|S|$, so $b^+|S|-nt\ge1$, and $t\le b$ because $t<b^+$ and no committee has cost strictly between $b$ and $b^+$. Hence $|S|\ge nt/b^++t/(bb^+)=q't$. For unit costs and $b=k<m$, we have $b^+=k+1$, and $q'$ is the quota that \citet[Theorem~8.2]{BGP2026} use for approval ballots. The returned committee is therefore in the additament core+ at the Hare quota and in the additament core at the Droop quota, which proves \Cref{thm:unary}.

\paragraph{Fractional deviations at the Droop quota.} For fractional deviations, no shift of the quota that depends only on $n$, $m$, and $b$ suffices. Take two voters, three unit-cost candidates $a,b,d$, budget one, utilities $(1,0,0)$ and $(\varepsilon,1,0)$ for $a,b,d$ and a rational $0<\varepsilon<1$, and $W=\{d\}$. Both allowances $a_i(W)$ equal one, so every deviation that blocks $W$ satisfies $y_1\le z_a$ and $y_2\le\varepsilon z_a+z_b$, and hence $y_1+y_2\le(1+\varepsilon)\cost(z)$. The deviation with $y=(1,\varepsilon)$ and $z_a=1$ blocks $W$ at the Droop quota, where $n/b^+=1$, but no deviation with $\sum_iy_i\ge q'\cost(z)$ for some $q'>1+\varepsilon$ blocks $W$. For a fixed election, a sufficiently small shift does suffice: there are finitely many committees, and every committee blocked at the Droop quota is blocked by a deviation with $\sum_iy_i>(n/b^+)\cost(z)$, which remains affordable at every quota $q'$ with $q'\cost(z)\le\sum_iy_i$. In the example with $\varepsilon=2^{-L}$, however, the committee $W$ is blocked at a quota $q'$ only if $q'\le1+2^{-L}$, and the bound on the number of steps grows with the inverse of the shift. An exact algorithm at the Droop quota would in particular compute core+ committees at the Droop quota for approval ballots, which \citet{BGP2026} leave open.

\end{document}